\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{xcolor}
\usepackage{graphicx}
\usepackage{array}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,shapes.misc,patterns,calc}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black,bookmarksnumbered=true]{hyperref}
\usepackage{bookmark}
\newcommand{\papertitle}{What the objective identifies: coarse couplings, exponents and geometry in neural renormalization group and machine-learned holography}
\newcommand{\paperkeywords}{neural renormalization group, normalizing flows, identifiability, inverse renormalization group, block-spin renormalization, exact holographic mapping, wavelets, forest distance}
\hypersetup{pdftitle={\papertitle},pdfauthor={Yan Ru Pei},pdfkeywords={\paperkeywords}}
\newcommand{\authoraffiliation}{Independent researcher, USA}
\newcommand{\fundingstatement}{This research received no external funding.}
\newcommand{\competingstatement}{The author declares no competing interests.}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{result}{Result}
\newtheorem{numres}{Numerical result}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Pp}{\mathbb P}
\newcommand{\E}{\mathbb E}
\newcommand{\1}{\mathbf 1}
\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\UV}{\mathrm{UV}}
\newcommand{\IR}{\mathrm{IR}}
\newcommand{\dec}{\mathrm{dec}}
\newcommand{\KK}{\mathsf K}
\newcommand{\GG}{\mathsf G}
\newcommand{\degG}{\deg_\Gamma}
\newcommand{\Dang}{D_{\mathrm{ang}}}
\newcommand{\Drad}{D_{\mathrm{rad}}}
\makeatletter\g@addto@macro\bfseries{\boldmath}\makeatother
\newcommand{\figpanel}[2]{\includegraphics[width=#2]{figures/#1.pdf}}
\newcommand{\widedisplaybegin}{}
\newcommand{\widedisplayend}{}
\title{\papertitle}
\author{Yan Ru Pei\\[0.3em]\small\authoraffiliation\\[0.15em]\href{mailto:yanrpei@gmail.com}{\texttt{yanrpei@gmail.com}}}
\date{November 2026 \\[0.3em] \small Website revision dated 16 December 2026}
\newcommand{\backmatterbefore}{}
\newcommand{\dataheading}{\paragraph{Data availability.}}
\newcommand{\backmatterafter}{%
\paragraph{Funding.} \fundingstatement

\paragraph{Competing interests.} \competingstatement

\paragraph{Version note.} This website edition revises the title, corrects five numerical or methodological
details and clarifies the scope of the RGFlow results. The \href{https://doi.org/10.5281/zenodo.24042562}{original preprint}
appeared in November 2026.}

\begin{document}
\maketitle

\begin{abstract}
Neural renormalization-group (RG) methods and machine-learned holographic maps train a network on lattice samples or on
a lattice action and read physics off the result: coarse couplings, critical exponents, or an emergent bulk geometry. We
ask which of these outputs the training objective and the readout themselves determine. For a bijection trained by a
divergence to a factorized target, with coercive polynomial fine and coarse actions, every admissible coarse coupling
attains zero loss through a smooth optimal-transport map. These maps respect all shared orthogonal symmetries of the
two laws, so imposing those symmetries alone leaves the coupling undetermined. Locality can select it: in the Gaussian chain a
zero-loss linear map that is local below the coarse correlation length has the decimation coupling, the threshold is
sharp, and on the square lattice no finite-range linear map reaches zero loss. A Gaussian kernel on a network graph yields
a distance bounded above and below by the graph distance whatever the data. Exact Haar latents of a one-dimensional
power-law Gaussian give an isotropic hyperbolic geometry on same-level pairs and interior chains, with a distinct decay rate
along chains through the wavelet's jumps. A free-fermion computation ties this difference to the anisotropy reported for the
exact holographic mapping. We then re-examine three
published pipelines. A hyperbolicity test of neural-RG holography is passed by kernels built without boundary data. In
RGFlow at the reported sizes, general linear maps reach zero loss at every tested coarse mass. In small, unconverged
runs in RGFlow's class of real-valued non-volume-preserving (RealNVP) flows, the $\phi^4$ endpoints depend on the start
and the Gaussian-sector losses are lowest near the decimation value. In inverse RG of the three-dimensional spin glass, with a ten-parameter stand-in
upscaler on small lattices, the one clean upscaler that closes under blocking reproduced the forward Monte Carlo RG fixed
point of its training pair, non-closing ones drifted, and the lower training loss went to a non-closing upscaler in both
training pairs. The sharp results are Gaussian. We close with diagnostics, each with a recipe.
\end{abstract}

\section{Introduction}\label{sec:intro}

Learned renormalization group (RG) proposes to let a neural network find the coarse-graining map that real-space RG
otherwise designs by hand. Real-space mutual-information schemes train a coarse-graining filter to keep the information
a block shares with its environment~\cite{KochJanuszRingel2018,Lenggenhager2020,Gokmen2021}. Neural-network RG trains a
hierarchical bijection from a lattice field to independent latents~\cite{LiWang2018}, and has been used to read an
emergent bulk geometry off the trained map~\cite{HLWY2020}. Machine-learning RG learns RG transformations from data
without human supervision to characterize the Ising critical point~\cite{HouYou2023}. RGFlow (Zhao, Fogler and
You~\cite{ZFY2026}; not to be confused with the RG-Flow image model of Hu et al.~\cite{HuRGFlow2022}) trains a bijection
together with the coarse couplings and reads an RG flow and a critical exponent off them. Inverse RG, which goes back to Ron,
Swendsen and Brandt~\cite{RSB2002} and was formulated with neural networks by Bachtis et al.~\cite{Bachtis2022}, iterates an
upscaler trained on one pair of lattice sizes to generate lattices that were never simulated~\cite{Bachtis2024b}.

Real-space RG has a classical lesson about such readings: the coarse-graining map is far from unique, and only part of
what it produces is independent of the choice. Wegner showed that every fixed point comes with a class of equivalent fixed
points and that the exponents of redundant operators depend on the RG equation~\cite{Wegner1974}. Bell and Wilson found
that the eigenvalues of finite-lattice approximations to a linear Gaussian RG depend on a free rescaling
parameter~\cite{BellWilson1974,BellWilson1975}. Hasenfratz and Niedermayer used the non-uniqueness of the perfect action,
whose range depends on the block transformation, to make it short-ranged~\cite{HasenfratzNiedermayer1994}. Rosten observed
that without a quasi-locality restriction an exact RG has ``an uncountable infinity of fixed-points, with a continuous
spectrum of RG eigenvalues''~\cite[\S III\,B]{Rosten2012}. The question for learned RG is which of its outputs inherit
this freedom.

Three pipelines from this line report physical quantities read off trained maps. RGFlow trains a bijection $T$ from a
lattice $\phi^4$ field $\phi$ to latents $(\psi,\eta)$, where $\psi$ should follow a coarse law $P_\IR(\psi;K_\IR)$ and the
$\eta$ independent standard normals, with $K_\IR$ optimized jointly with $T$. Zhao, Fogler and You write that ``after reaching
a local optimum, a unique set of predicted coarse-grained coupling $K_\IR$ will be associated with the fined-grained couplings
$K_\UV$''~\cite[v1 p.~4; MLST \S2]{ZFY2026}, and extract a correlation-length exponent $\nu$ from the learned map
$K_\UV\mapsto K_\IR$. In neural-RG holography~\cite{HLWY2020} a hierarchical bijection maps a critical boundary field to
bulk noise, a Gaussian kernel on the network's bulk graph is fitted, and a distance $D$ between bulk sites is read off their
residual mutual information; Hu, Li, Wang and You find that $D$ grows like $\ln r$ with the lateral separation $r$ and
linearly with the number of layers between a site and its ancestor, and write that ``these scaling behaviors agree with the
geometry of a three-dimensional hyperbolic space $H^3$''~\cite[p.~8, Eq.~(18)]{HLWY2020}. In inverse RG of the
three-dimensional Edwards--Anderson spin glass~\cite{Bachtis2024b}, an upscaler trained on lattices of linear size $8$ and
$16$ generates lattices up to size $128$, and two-lattice matching on them gives ``the correlation length exponent as
$\nu=1.35(5)$''~\cite[v2 p.~5]{Bachtis2024b}.

This paper asks which of these outputs the training objective and the readout determine. We call a quantity
\emph{identified by the objective} in a class of maps if it takes the same value at every global minimizer of the
objective in that class (Section~\ref{sec:profile} gives the profile-loss form). A quantity that is not identified is set by something else: the class of maps, the
initialization, the optimizer, or the readout ansatz. That is an inductive bias in the usual sense of machine learning, and
it can be a good one: locality below the correlation length, an inductive bias, is what selects the physical coupling in
Result~\ref{res:1d} below. The question is which reported outputs depend on which bias.

\begin{figure}[tp]
\centering
\figpanel{fig1}{0.95\textwidth}
\caption{Three pipelines that read couplings, exponents or geometry from a learned map. Each row runs from the probe (left) through the learned map
and the readout to the reported quantity (right). The shaded notes say what fixes the reported quantity, and the evidence
differs by row. Neural-RG holography (theorem, asymptotic; numerical test at the published size): the readout is computed
from a kernel of the form $mI+{}$(weighted Laplacian of the design graph), its two laws hold, up to constants, for every
such kernel with couplings in a fixed box (Result~\ref{res:forest}), and data-free kernels pass the published test
(Numerical result~\ref{num:eq18}). RGFlow: over all smooth bijections every admissible coarse coupling is an exact zero
of the loss (theorem, Result~\ref{res:zeros}); within RGFlow's RealNVP class the loss at a fixed training budget depends
on the coupling (small unconverged computation, Numerical result~\ref{num:phi4}; $\nu$ not computed). Inverse RG
(small-lattice computation with a ten-parameter stand-in upscaler, Section~\ref{sec:irg}): the one clean upscaler that
closes under blocking kept the fixed point at the forward-MCRG value of its training pair, non-closing ones drifted with
the generated size, and in both training pairs the lower training loss went to a non-closing upscaler
(Fig.~\ref{fig:irg}).}
\label{fig:pipelines}
\end{figure}

\paragraph{Summary of results.}
\begin{itemize}
\item \textbf{Result~\ref{res:zeros}: the objective does not select the coarse coupling} (Section~\ref{sec:objective}).
For a bijection trained by a divergence to a factorized target, with coercive polynomial fine and coarse actions, every
admissible coarse coupling is attained by a smooth optimal-transport map with zero loss. Each such map respects the
orthogonal symmetries that act identically on the field and latents and preserve both laws. Imposing those symmetries
alone leaves the coupling undetermined.
\item \textbf{Result~\ref{res:1d}: locality selects decimation} (Section~\ref{sec:1d}). In the Gaussian chain, a
zero-loss linear map that is local on a scale shorter than the coarse correlation length has the decimation coupling, and
exact maps for every other coarse mass exist exactly at that scale. So the threshold is sharp, a fixed locality budget
identifies the coupling only among coarse theories whose correlation length exceeds it, and the exponent $\nu$ read off an
unconstrained exact minimizer can take any value.
\item \textbf{Result~\ref{res:2d}: no exact local map in two dimensions} (Section~\ref{sec:2d}). On the square lattice no
finite-range linear map reaches zero loss for a nearest-neighbour coarse family.
\item \textbf{Result~\ref{res:forest}: kernel readouts return the network graph} (Section~\ref{sec:forest}). A Gaussian
kernel supported on the network's graph produces Chebotarev's forest distance, which we bound above and below by the graph
distance with explicit constants, whatever the data.
\item \textbf{Result~\ref{res:haar}: exact wavelet latents carry a dichotomy} (Section~\ref{sec:haar}). For exact Haar
latents of a one-dimensional power-law Gaussian of scaling dimension $\Delta$, correlations decay at $(1+\Delta)\ln2$ per
layer on same-level pairs and interior chains, an isotropic hyperbolic geometry, and at $(1-|\Delta|)\ln2$ per layer on
chains through the wavelet's jumps. A computation in the free-fermion model indicates that this accounts for the anisotropy
reported for the exact holographic mapping of Qi and of Lee and Qi~\cite{Qi2013,LeeQi2016}.
\item \textbf{Three case studies} (Section~\ref{sec:cases}), rerunning the published test or objective where the
published information allows. Data-free kernels pass the hyperbolicity test of neural-RG holography. In RGFlow, general
linear maps reach zero loss at every tested coarse mass. In RGFlow's RealNVP class, the end-of-budget losses vary with
the coarse coupling, and the learned $\phi^4$ coupling varies with the start ($\nu$ was not computed). In inverse RG,
with a stand-in upscaler on small lattices, the one clean upscaler
that closes under blocking reproduced the forward Monte Carlo RG (MCRG) fixed point of its training pair, and non-closing
ones drifted.
\item \textbf{Diagnostics} (Table~\ref{tab:diagnostics}): a data-free null, a locality budget, the spread and loss
profile, and a closure check, each with a recipe.
\end{itemize}

\paragraph{Scope.} The sharp results are Gaussian, and this is intentional: for Gaussian fields and linear maps the zero set
of the objective can be written down rather than sampled. Result~\ref{res:zeros} holds as stated for the $\phi^4$ actions of
RGFlow; Results~\ref{res:1d}--\ref{res:haar} concern Gaussian actions, linear maps, Gaussian kernels and exact Gaussian
latents. Beyond the Gaussian sector we report two small computations, statistical evidence rather than theorems: $\phi^4$
in RGFlow's architecture at one fine coupling, with two seeds per coupling and short runs from shifted starts, unconverged,
so we report losses at a fixed training budget and no $\nu$; and inverse RG with a ten-parameter stand-in upscaler at linear
sizes $4$, $8$ and $16$ ($16$ not equilibrated), where closure was chosen as the stratifier after the runs and one clean
closing upscaler supports the closing branch. We had no access to the published trained networks, so every statement about
the pipelines concerns their objective, their readout and their reported numbers.

\paragraph{Earlier work.} Result~\ref{res:zeros} specializes flow and nonlinear-ICA
non-identifiability~\cite{HyvarinenPajunen1999,Khemakhem2020}, in the optimal-transport view of RG of Cotler and Rezchikov~\cite{CotlerRezchikov2023PRD}. We are not aware of Results~\ref{res:1d}
and~\ref{res:2d} in the literature; they sharpen the uniqueness argument of~\cite[App.~B]{ZFY2026} and parallel Lenggenhager
et al.~\cite{Lenggenhager2020}. For inverse RG, Bachtis proves in concurrent work that forward-consistent inversion is exact
at the fixed point~\cite{Bachtis2026}. Section~\ref{sec:prior} gives the comparison in detail.

\paragraph{Organization.} Section~\ref{sec:setting} sets up the pipelines, Sections~\ref{sec:objective}--\ref{sec:readouts}
state the Results (proofs in Appendices~\ref{app:objective}--\ref{app:haar}), Section~\ref{sec:cases} re-examines the
pipelines, and Sections~\ref{sec:diagnostics}--\ref{sec:disc} give diagnostics, earlier work and limits.

\section{Setting}\label{sec:setting}

\subsection{Bijective learned RG}

Let $\phi\in\R^n$ be a lattice field with law $P_\UV\propto e^{-S_\UV}$. A learned RG map is a diffeomorphism
$T:\R^n\to\R^n$, $\phi\mapsto z=(\psi,\eta)$, where $\psi\in\R^{n_c}$ lives on a coarse sublattice and $\eta\in\R^{n-n_c}$
collects the remaining (``irrelevant'') latents. Following~\cite{ZFY2026}, $\psi$ is zero-padded onto the fine lattice
(placed at one site per cell) and $\eta$ fills the other sites, so $z$ is itself a field on the fine lattice and a lattice
permutation acts on $\phi$ and on $z$ by the same matrix; this is what ``zero-padded latents'' means below. The target is
\begin{equation}\label{eq:target}
Q_K:=P_\IR(\cdot\,;K)\otimes\gamma_{n-n_c},\qquad P_\IR(\psi;K)\propto e^{-S_\IR(\psi;K)},
\end{equation}
with $\gamma_d$ the standard Gaussian on $\R^d$ and $K$ a vector of coarse couplings; in RGFlow the independence of $\eta$
is built in~\cite[v1 p.~3]{ZFY2026}. The pair $(K,T)$ is trained by minimizing~\cite[Eq.~(10)]{ZFY2026}
\widedisplaybegin
\begin{equation}\label{eq:loss}
L(K,T)=\E_{z\sim Q_K}\bigl|\nabla_z\bigl(S_Z(z;K)+\log|\det J_{T^{-1}}(z)|\bigr)-\nabla_z\bigl[S_\UV\bigl(T^{-1}(z)\bigr)\bigr]\bigr|^2,
\end{equation}
\widedisplayend
where $S_Z=-\log Q_K$ up to a constant. The expectation is over the target: $z$ is drawn from $Q_K$, mapped back to
$T^{-1}z$, and the loss compares the gradients of the two log-densities, as in score matching. So RGFlow uses the action
$S_\UV$ and no Monte Carlo samples; the other two pipelines train on samples.
When $T$ and $T^{-1}$ are $C^2$, $L(K,T)$ is the Fisher divergence $D_F(Q_K\,\|\,T_\#P_\UV)$ between the target and the
law $T_\#P_\UV$ of $T(\phi)$ for $\phi\sim P_\UV$, $D_F(P\|Q)=\E_P|\nabla\log P-\nabla\log Q|^2$, so it vanishes exactly when
$T_\#P_\UV=Q_K$ (Lemma~\ref{lem:zero} in Appendix~\ref{app:objective}). We call such a pair $(K,T)$ \emph{exact}; exact
pairs are the global minimizers of~\eqref{eq:loss}. For Gaussian $P_\UV$, $Q_K$ and linear $T$, exactness is the matrix
identity $T^{\mathsf T}\Omega_ZT=\Omega_\UV$ between the precision matrices~\cite[Eq.~(B1)]{ZFY2026}.

\paragraph{What is trained in practice.} RGFlow implements $T$ by RealNVP coupling modules, three RGFlow layers deep, on a
coarse lattice of $2\times2$ sites (and $3\times3$ in the published version)~\cite[v1 pp.~4, 7]{ZFY2026}. Each coupling
splits the field into two channels, keeps one (the conditioner $c$) and updates the other as $x\leftarrow x\,e^{s(c)}+t(c)$,
with scale $s$ and translation $t$ computed by $3\times3$ convolutional networks; the channels alternate between couplings.
Each coupling is block-triangular, with an identity block and a block $\operatorname{diag}(e^{s})$, so its log-Jacobian is
the sum of the entries of $s$. If the scale networks output constants and the map is linear, the determinant of its
Fourier symbol is therefore the same at every momentum; Section~\ref{sec:rgflow} shows that this constraint shapes what
the class selects. The authors report an error in the $K_\IR$ gradient (``since the samples were detached from the
distribution, the gradients of $r$ and $u$ could not be passed correctly to themselves'') and that the two gradients ``share
the same local minimum'' in their 2D runs~\cite[v1 p.~10, Note added]{ZFY2026}.\footnote{We quote~\cite{ZFY2026} from arXiv v1. The published version keeps the uniqueness sentence (\S2, p.~5), the
``substantial freedom'' sentence (p.~3) and the Note added (p.~12); it adds $3\times3$ runs, gives $\nu=0.885\pm0.015$ at
$2\times2$ in the text (p.~9) and $0.855\pm0.015$ in Table~1, and attributes the $4\%$ deviation at $3\times3$ to
neglected higher-order couplings.}

\subsection{Correlation readouts}\label{sec:readout-setting}

In neural-RG holography~\cite{HLWY2020} a hierarchical bijection maps a $32\times32$ boundary field to bulk variables
arranged in five layers of decimators: one renormalized variable per $2\times2$ block flows to the next layer, and ``the
other three decimated variables are positioned into the bulk''~\cite[p.~5]{HLWY2020}. In a second stage the bulk prior
is relaxed to a Gaussian $\propto e^{-\zeta^\dagger\KK\zeta}$, fitted ``with the trained EHM held fixed''~\cite[Fig.~2]{HLWY2020},
so the data enter the readout only through the fitted couplings. The kernel is nonzero ``if and only if $\zeta_i$ and
$\zeta_j$ are nearest neighbors in the bulk, including neighbors inter-scale and intra-scale''~\cite[App.~E]{HLWY2020},
\widedisplaybegin
\begin{equation}\label{eq:E1}
\KK=\sum_{\langle ij\rangle}\lambda_{ij}\bigl(|i\rangle\langle i|+|j\rangle\langle j|-|i\rangle\langle j|-|j\rangle\langle i|\bigr)+mI,
\qquad\lambda_{ij},m>0
\end{equation}
\widedisplayend
\cite[Eq.~(E1)]{HLWY2020}, with translation invariance imposed at each scale, and the bulk correlations are read from
its inverse~\cite[p.~7]{HLWY2020}. With $\GG=\KK^{-1}$ and $\rho_{ij}=\GG_{ij}/\sqrt{\GG_{ii}\GG_{jj}}$, the readout
is\footnote{Eq.~(16) of~\cite{HLWY2020} is printed without the square on the numerator; we use the scale-invariant form
$I=-\frac12\ln(1-\rho^2)$, which is the only reading invariant under $\KK\to c\KK$. A different prefactor, such as the
complex-Gaussian $-\ln(1-|\rho|^2)$, is absorbed into $I_0$.}
\widedisplaybegin
\begin{equation}\label{eq:readout}
I_{ij}=-\tfrac12\ln(1-\rho_{ij}^2),\qquad d_{ij}=-\xi\ln\frac{I_{ij}}{I_0},\qquad D(A:B)=\operatorname*{avg}_{i\in A,\,j\in B}d_{ij},
\end{equation}
\widedisplayend
where ``the correlation length $\xi$ and the information unit $I_0$ are global fitting parameters'' and $A,B$ are
decimators~\cite[Eqs.~(14)--(17)]{HLWY2020}. If correlations decay like $e^{-d/\xi}$ with bulk distance $d$, as in a
holographic bulk, then $d=-\xi\ln(I/I_0)$ inverts that relation. Eq.~(18) of~\cite{HLWY2020} then reports $D\propto\ln r$
between decimators of one layer at lateral separation $r$, and $D\propto k$ along the radial direction, with $k$ the number
of layers separating a decimator from its ancestor, as in their Fig.~7.\footnote{Eq.~(18) writes the radial
law as $D(x_1,x_2,z:x_1,x_2,z+r)\propto r$ with $z=2^l$; Fig.~7 plots it against the layer difference $1,\dots,4$, our $k$,
and we follow the figure. The caption of Fig.~7 lists the panels in the opposite order to their axis labels. In the
Introduction, Sections~\ref{sec:readout-setting}, \ref{sec:forest} and~\ref{sec:hlwy} and Appendix~\ref{app:forest}, $r$ is a
lateral separation; elsewhere it is the fine mass.}

The second kind of readout uses the \emph{exact} latent law of a linear hierarchical map, which is Gaussian for a Gaussian
boundary field. For the Haar transform this is the exact holographic mapping of Qi~\cite{Qi2013}, ``mathematically identical
to performing a wavelet decomposition''~\cite[\S III\,A]{LeeQi2016}.

The third pipeline, inverse RG, works with discrete spins and an upscaler $U$ rather than a bijection. $U$ maps a
configuration of linear size $\ell$ to one of size $2\ell$, and majority-rule blocking $B$ maps back. We say that $U$
\emph{closes} under blocking if $B(U(\sigma))=\sigma$ for every configuration $\sigma$, that is, if blocking a generated
lattice returns the lattice it was generated from. Section~\ref{sec:irg} describes the pipeline and our stand-in upscaler.

\subsection{Identifiability through the profile loss}\label{sec:profile}

For a class $\mathcal T$ of maps define the profile loss $L^*_{\mathcal T}(K)=\inf_{T\in\mathcal T}L(K,T)$. We say $K$ is
identified in $\mathcal T$ if $\operatorname{argmin}_KL^*_{\mathcal T}$ is a single point; when the infimum is attained this is
the definition of the Introduction, and it also covers classes without exact zeros. Three different things can fix a
reported coupling. \emph{Non-identification}: the
profile loss is minimal on a set of couplings, as for the unconstrained class (Result~\ref{res:zeros}). \emph{Class
dependence}: the minimizer is unique but moves when $\mathcal T$ changes, as for local linear maps (Result~\ref{res:1d}) or
RealNVP maps (Section~\ref{sec:rgflow}). \emph{Optimization dependence}: trained end points differ across starts, seeds or
gradient implementations because training does not reach the argmin. Only $K$ is at stake: the map is never identified,
since, for instance, $\eta\mapsto-\eta$ preserves exactness. In machine-learning terms this is the identifiability of the
parameters of a flow's base distribution. Gaussian linear ICA is the textbook non-identifiable case~\cite{Comon1994}, and
restricting the function class is a standard route to identifiability~\cite{Gresele2021,Buchholz2022}; Results~\ref{res:1d}
and~\ref{res:2d} compute where locality does and does not restore it.

\section{The objective does not select the coarse coupling}\label{sec:objective}

\begin{result}[Every coarse coupling is an exact zero]\label{res:zeros}
Let the fine action and every coarse action be polynomials that grow without bound in every direction (coercive), as in
all cases of RGFlow. Then for every coarse coupling $K$ the optimal-transport (Brenier) map that pushes the data law to
the target $Q_K$ is a smooth bijection with zero loss, and it commutes with every orthogonal symmetry that acts by the same
matrix on the field and on the zero-padded latents (Section~\ref{sec:setting}) and preserves both laws. So the exact zeros
of the loss project onto the whole family of coarse couplings, in every class of maps that contains these transport maps.
(Formal statement: Theorem~\ref{thm:zeros}.)
\end{result}

Physically, the objective asks only that the latents $\eta$ be independent standard noise and that $\psi$ have the coarse
law for \emph{some} $K$, and every $K$ allows that. The symmetries in Result~\ref{res:zeros} include translations by a
cell, rotations and reflections of the lattice about a coarse ($\psi$) site, and the sign flip $\phi\mapsto-\phi$, so
imposing them does not help. For the $\phi^4$ family of~\cite{ZFY2026} the coarse action is coercive when the quartic
coupling is positive (any mass), or when it vanishes and the mass is positive. For Gaussian laws the zero is explicit: the
Brenier map from $N(0,\Sigma_\UV)$ to $N(0,\Sigma_Z)$ is the linear map
$\Sigma_\UV^{-1/2}(\Sigma_\UV^{1/2}\Sigma_Z\Sigma_\UV^{1/2})^{1/2}\Sigma_\UV^{-1/2}$. Since $T_K$ pushes $P_\UV$ exactly to $Q_K$,
it is a zero of every divergence that vanishes only when the laws coincide, such as the forward or reverse Kullback--Leibler
divergence, so the result applies equally to other schemes that learn coarse couplings jointly with a bijection, such as the
super-resolving flows of Bauer et al., which ``introduce the couplings of the base or target actions as learnable
parameters''~\cite[\S V]{Bauer2025}; we make no statement about their results.

That a flow objective leaves the parameters of its base distribution open is an instance of the non-identifiability of
nonlinear ICA and flows: any random vector can be mapped to independent standard Gaussians~\cite{HyvarinenPajunen1999}, so
that ``there are infinitely many ways of defining independent components''~\cite[App.]{Khemakhem2020}
(see also~\cite[\S2.2]{Papamakarios2021}), and measure-preserving maps of the prior give further solutions with the same
likelihood~\cite{Gresele2021,Buchholz2022}. Cotler and Rezchikov cast exact RG as optimal transport with the smooth Brenier
map and note that many reparametrizations transform a fixed distribution in the same way~\cite[\S6.1]{CotlerRezchikov2023PRD};
there the target is fixed by the RG scheme, with no free coarse coupling. Smoothness on all of $\R^n$ is a theorem of
Cordero-Erausquin and Figalli~\cite{CorderoFigalli2019}, and equivariance follows from McCann's uniqueness of monotone
maps~\cite{McCann1995}. To our knowledge, what is new is the statement for a parametrized coarse target, with a smooth,
symmetry-respecting zero at every admissible coupling. These zeros show that imposing the proposed equivariance
alone~\cite[\S V]{ZFY2026} leaves $K_\IR$ undetermined.

Two limits of scope matter for the case studies. Result~\ref{res:zeros} concerns the unconstrained class of
diffeomorphisms; for the RealNVP class that RGFlow trains we do not know whether exact zeros exist (Remark~\ref{rem:scope}),
and Section~\ref{sec:rgflow} computes what that class does. And the reported gradient error in RGFlow's $K$
update~\cite[v1 p.~10, Note added]{ZFY2026} does not change the zero set: at an exact zero the integrand of~\eqref{eq:loss}
vanishes identically, so exact zeros are stationary for the reported update as well as for the correct one. Whatever selects
$K$ in practice is therefore a restriction of the class of maps, or the initialization and the optimizer.

\section{Locality selects decimation}\label{sec:locality}

\subsection{One dimension}\label{sec:1d}

Let $r>0$. The fine Gaussian chain has action
$S_\UV(\phi)=\frac12\sum_i[(\phi_{i+1}-\phi_i)^2+r\phi_i^2]$, and the coarse target is $P_\IR(\cdot\,;r_\IR)\otimes\gamma$,
where $P_\IR$ has action $\frac12\sum_k[(\psi_{k+1}-\psi_k)^2+r_\IR\psi_k^2]$ and $\gamma$ is the law of independent
standard normal latents $\eta_k$ (Eqs.~(11) and~(13) of~\cite{ZFY2026}, where $\eta$ is called $\xi$). Group the fine
sites into cells $\Phi_k=(\phi_{2k},\phi_{2k+1})$. A linear map $T:\phi\mapsto(\psi,\eta)$ that commutes with translation
by one cell, $(T\phi)_k=\sum_jA_j\Phi_{k+j}$ with $2\times2$ matrices $A_j$, has the symbol
$\tilde T(q)=\sum_jA_je^{ijq}$. We call $T$ \emph{exact} if $T_\#P_\UV=P_\IR(r_\IR)\otimes\gamma$; this is the zero set
of the RGFlow loss (Lemma~\ref{lem:zero}), and in Fourier space it reads~\cite[Eq.~(15)]{ZFY2026}
\widedisplaybegin
\begin{equation}\label{eq:symbol}
\tilde T(q)^\dagger\,\Omega_Z(q)\,\tilde T(q)=\Omega_\UV(q),\qquad \Omega_Z=\operatorname{diag}(\omega_{r_\IR},1),\quad
\omega_m(q)=m+2-2\cos q,
\end{equation}
\widedisplayend
with $\Omega_\UV(q)$ the $2\times2$ Fourier block of $S_\UV$, whose determinant is $\omega_{r_0}(q)$ for
\begin{equation}\label{eq:r0}
r_0:=r^2+4r .
\end{equation}
Let $\kappa_m>0$ be defined by $\cosh\kappa_m=1+m/2$. It is the inverse correlation length of the mass-$m$ chain
\cite[Eq.~(20)]{ZFY2026}. The value $r_0$ is the decimation flow~\cite[Eq.~(18)]{ZFY2026}, for which
$\kappa_{r_0}=2\kappa_r$.

\begin{result}[Locality identifies the one-dimensional flow, sharply]\label{res:1d}
Suppose an exact linear map is local on a scale shorter than the coarse correlation length: its symbol extends
holomorphically to a strip $|\mathrm{Im}\,q|<\delta$ with $\delta>\kappa_{r_\IR}$ (this holds, for instance, when its taps
are bounded by $Ce^{-\delta|j|}$). Then its coarse mass is the decimation value $r_\IR=r_0=r^2+4r$. Conversely, for every
$r_\IR>0$ there is an exact map whose symbol is holomorphic on $|\mathrm{Im}\,q|<\kappa_{r_\IR}$: decimation followed by a
one-sided filter on the coarse field. So the threshold cannot be lowered. (Formal statement: Theorem~\ref{thm:1d}.)
\end{result}

Physically, locality below the coarse correlation length $1/\kappa_{r_\IR}$ selects decimation; only the coupling is pinned,
not the map (Section~\ref{sec:profile}). Without locality, every linear flow $r_\IR=\lambda r$
with $\lambda>1$ is realized by exact maps, and the Gaussian exponent read off such a flow is $\nu=\ln2/\ln\lambda$, which
can take any value in $(0,\infty)$ (Corollary~\ref{cor:nu}). The localization length of these maps diverges near the
Gaussian fixed point; for $\lambda=2$ it is $2.25$, $7.08$ and $22.4$ cells at $r=10^{-1},10^{-2},10^{-3}$. This is a
bijective-map instance of Rosten's continuous spectrum without quasi-locality~\cite[\S III\,B]{Rosten2012}.

\paragraph{A fixed locality budget.} Result~\ref{res:1d} compares the locality scale with a coarse correlation length that
training has yet to return, whereas a practitioner fixes a budget in advance, a decay rate $\delta$ of the taps.
Theorem~\ref{thm:1d}(a) excludes every coarse mass with $\kappa_{r_\IR}<\delta$ except $r_0$, and Theorem~\ref{thm:1d}(b)
supplies maps for the rest, so the exact maps with symbols holomorphic on $|\mathrm{Im}\,q|<\delta$ realize exactly the
coarse masses
\[
\{r_0\}\cup\{r_\IR:\kappa_{r_\IR}\ge\delta\}:
\]
decimation, and every coarse theory whose correlation length $1/\kappa_{r_\IR}$ is at most the locality scale $1/\delta$. So
locality alone identifies the coupling only when the locality scale lies below the coarse correlation length. The
practitioner-facing form is the converse in Corollary~\ref{cor:nu}: near the Gaussian fixed point the coarse correlation
length diverges, so a family of exact maps with $r_\IR(r)\to0$ that stays local on a fixed strip has $r_\IR=r^2+4r$ once
$\kappa_{r_\IR}<\delta$, hence eigenvalue $4=2^2$ and $\nu=\frac12$. The non-local minimizers are also visible to a check
that~\cite{ZFY2026} already use: they violate $\kappa_\IR=2\kappa_\UV$~\cite[Eq.~(21)]{ZFY2026}, since
$\kappa_{r_\IR}\ne\kappa_{r_0}=2\kappa_r$. Imposing that relation is the classical way of fixing a free parameter of an RG
transformation; in the bijective setting locality below the coarse correlation length achieves the same.

\paragraph{Why it holds: a determinant identity continued off the real axis.} The exactness condition~\eqref{eq:symbol} is
an identity between matrix functions on the real torus. If $\tilde T$ is holomorphic on a strip, so is
$\tilde T^*(q):=\tilde T(\bar q)^\dagger$, and the identity $\tilde T^*\Omega_Z\tilde T=\Omega_\UV$ continues to the strip.
Its determinant reads $\det\tilde T^*\cdot\omega_\IR\cdot\det\tilde T=\det\Omega_\UV$. The coarse dispersion vanishes at an
imaginary momentum set by the coarse correlation length, $\omega_{r_\IR}(i\kappa_{r_\IR})=0$. If that point lies in the
strip, the fine determinant must vanish there too, and in one dimension this pins $r_\IR=r_0$
(Figure~\ref{fig:locality}(a)). Sharpness comes from a spectral factor: the ratio $\omega_{r_0}/\omega_{r_\IR}$ is $|g|^2$ on
the unit circle, with $g$ as in~\eqref{eq:g}, so composing decimation with the one-sided filter $g$ changes the coarse mass
while keeping the map exact; the filter's only pole sits at the threshold.

\subsection{Two dimensions}\label{sec:2d}

On $\Z^2$ let
$S_\UV(\phi)=\frac12\sum_x[\sum_{\mu=1,2}(\phi_{x+e_\mu}-\phi_x)^2+r\phi_x^2]$, group sites into $2\times2$ cells, and
take the target $P_\IR(\cdot\,;r_\IR)\otimes\gamma$ with one coarse site per cell, dispersion
$\omega_\IR(q)=r_\IR+4-2\cos q_1-2\cos q_2$ (the nearest-neighbour family of~\cite{ZFY2026} at quartic coupling $0$), and
three standard normal latents per cell. Block-translation-invariant linear maps have $4\times4$ symbols $\tilde T(q_1,q_2)$.

\begin{result}[No exact local map in two dimensions]\label{res:2d}
Let $a(r_\IR)=\operatorname{arccosh}(1+r_\IR/4)$. No exact block-translation-invariant linear map has a symbol holomorphic on
a polystrip $|\mathrm{Im}\,q_1|,|\mathrm{Im}\,q_2|<\delta$ with $\delta>a(r_\IR)$. In particular no finite-range linear map is
exact, and the taps of an exact linear map cannot decay like $e^{-\delta|x|}$ for any $\delta>a(r_\IR)$, so the forced
localization length is at least about $\sqrt{2/r_\IR}$, which diverges as the coarse theory approaches criticality. (Formal
statement: Theorem~\ref{thm:2d}.)
\end{result}

The mechanism is the same determinant identity. In two dimensions the zero set of $\omega_\IR$ is a complex curve passing
through $(ia,ia)$, $a=a(r_\IR)$. On it the fine determinant would have to vanish identically, and an explicit factorization of
$\det\Omega_\UV$ (Lemma~\ref{lem:det2d}) shows that it does not. We do not know whether the threshold $a(r_\IR)$ is sharp.
Result~\ref{res:2d} is the map-level counterpart of the observation that perfect actions of free fields are ultralocal in one
dimension but only exponentially local in two~\cite{HasenfratzNiedermayer1994,BietenholzWiese1996}: demanding an exactly
nearest-neighbour coarse measure forces the map to be non-local on the scale of the coarse correlation length.
Figure~\ref{fig:locality}(b) shows both thresholds together with the decay rates fitted to exact linear maps found
numerically in one dimension.

\begin{figure}[tp]
\centering
\begin{minipage}{\textwidth}\centering
(a)\par
\begin{tikzpicture}[x=1.15cm,y=1.15cm,>={Stealth[length=1.8mm]},font=\small]
  \fill[black!10] (-3.3,-1.0) rectangle (3.3,1.0);
  \draw[black!60,dashed] (-3.3,1.0) -- (3.3,1.0) node[right,black] {$\mathrm{Im}\,q=\delta$};
  \draw[black!60,dashed] (-3.3,-1.0) -- (3.3,-1.0) node[right,black] {$\mathrm{Im}\,q=-\delta$};
  \draw[->] (-3.5,0) -- (3.6,0) node[right] {$\mathrm{Re}\,q$};
  \draw[->] (0,-2.2) -- (0,2.3) node[above] {$\mathrm{Im}\,q$};
  \foreach \x/\l in {-3.1416/{-\pi},3.1416/{\pi}} {\draw (\x,0.06) -- (\x,-0.06) node[below] {$\l$};}
  \foreach \y in {0.62,-0.62} {\draw[line width=0.9pt] (-0.09,\y-0.09) -- (0.09,\y+0.09); \draw[line width=0.9pt] (-0.09,\y+0.09) -- (0.09,\y-0.09);}
  \node[anchor=west] at (0.15,0.62) {$\pm i\kappa_{r_\IR}$: zeros of $\omega_{r_\IR}$};
  \foreach \y in {1.6,-1.6} {\draw[fill=white] (0,\y) circle (0.08);}
  \node[anchor=west] at (0.15,1.6) {$\pm i\kappa_{r_0}=\pm2i\kappa_r$: zeros of $\det\Omega_\UV$};
  \draw[fill=black] (-0.0,-0.62) circle (0.045);
  \node[anchor=east,align=right] at (-0.2,-0.55) {pole of $\tilde T_g$\\[-1pt] at $-i\kappa_{r_\IR}$};
\end{tikzpicture}
\end{minipage}

\medskip
\begin{minipage}{\textwidth}\centering
(b)\par
\figpanel{fig3}{0.8\textwidth}
\end{minipage}
\caption{Locality thresholds. (a) The mechanism of Result~\ref{res:1d}. The determinant of~\eqref{eq:symbol} is the
identity $\overline{\det\tilde T(\bar q)}\,\omega_{r_\IR}(q)\det\tilde T(q)=\omega_{r_0}(q)$, and it continues to wherever
$\tilde T$ is holomorphic. If the strip $|\mathrm{Im}\,q|<\delta$ (shaded) contains the zero $i\kappa_{r_\IR}$ of
$\omega_{r_\IR}$ (crosses), the right side must vanish there, which forces $\kappa_{r_\IR}=\kappa_{r_0}$ (open circles), that
is, $r_\IR=r_0$. The explicit minimizer $T_g$ is holomorphic up to its pole at $-i\kappa_{r_\IR}$ (dot), so the threshold
cannot be lowered. The panel shows a strip with $\delta>\kappa_{r_\IR}$, which no exact map with $r_\IR\neq r_0$ can have.
(b) Locality thresholds for exact block-translation-invariant linear maps of the Gaussian chain and (dashed) the square
lattice, $r=0.5$. Solid: the
one-dimensional threshold $\kappa_{r_\IR}=\operatorname{arccosh}(1+r_\IR/2)$ of Result~\ref{res:1d}. No exact map
with $r_\IR\neq r_0$ has a symbol holomorphic on a strip wider than $\kappa_{r_\IR}$ (shaded). The explicit map
$T_g$ attains the threshold, and decimation ($r_\IR=r_0=r^2+4r=2.25$, dotted) has finite range. Dashed: the
two-dimensional threshold $a(r_\IR)=\operatorname{arccosh}(1+r_\IR/4)$ of Result~\ref{res:2d}, which holds with no
exceptional coarse mass. Filled circles: decay rates fitted to the taps of numerically constructed exact maps on 64
cells (residual $\le8.7\times10^{-15}$); they equal $\kappa_{r_\IR}$ to four digits. At $r_\IR=4$ (open circle)
the taps reach the double-precision floor before the fit window closes, and the fitted rate (1.40 against
$\kappa=1.76$) is limited by that floor. Triangle (at the top edge, standing for an infinite decay rate): a search over finite-range kernels of widths 1 and 2 on
$N\ge6$ cells finds exact maps only at $r_\IR=r_0$, out of $r_\IR\in\{0.3,0.8,1.5,2.25,3.0,4.5\}$.}
\label{fig:locality}
\end{figure}

\section{What correlation readouts identify}\label{sec:readouts}

\subsection{Kernel readouts return the network graph}\label{sec:forest}

The readout~\eqref{eq:readout} is computed from the inverse of a kernel $\KK=mI+\sum_e\lambda_e(e_i-e_j)(e_i-e_j)^{\mathsf T}$
supported on a graph $\Gamma$, as in~\eqref{eq:E1}. Chebotarev's logarithmic forest distance is $\delta_{ij}=-\ln\rho_{ij}$,
where $\rho$ is the normalized inverse of such a kernel~\cite{Chebotarev2011}; it is the readout up to the fitting constants
$\xi,I_0$.

\begin{result}[The kernel readout is the forest distance of the design graph]\label{res:forest}
Let the couplings lie in a box $[\Lambda_-,\Lambda_+]$ with $\Lambda_->0$, let $m>0$, and let $\Gamma$ have maximal degree
$\degG$. Then $\delta$ is a metric, and $\alpha_1d_\Gamma-\beta\le\delta\le\alpha_2d_\Gamma$ with explicit constants that
depend only on $(m,\Lambda_\pm,\degG)$; the readout $d$ of~\eqref{eq:readout} equals $\xi(2\delta+\ln2I_0)$ up to a
one-sided error $\epsilon$. On the network of~\cite{HLWY2020}, with $\xi,I_0>0$ and the reading of App.~E given in Appendix~\ref{app:forest}, the
decimator distance $D$ is therefore bounded above and below by linear functions of the distance in the decimator graph, with constants independent of the network size, the boundary
action, the trained flow and the data. (Formal statement: Theorem~\ref{thm:forest} and Corollary~\ref{cor:eq18}.)
\end{result}

The decimator graph is a discrete hyperbolic filling of the boundary lattice~\cite{BonkSaksman2018}: its distance grows like
$2\log_2r$ between decimators at lateral separation $r$ and like $k$ between a decimator and its ancestor $k$ levels up
(Lemma~\ref{lem:dec}). So, in the large-network limit, $\Dang=\Theta(\ln r)$ and $\Drad=\Theta(k)$, the two laws
of~\cite[Eq.~(18)]{HLWY2020}, hold for every kernel of the form~\eqref{eq:E1} with couplings in a fixed box: they are
properties of the design graph. At the published size (lateral separations of at most $8$ decimators, of which the fit uses
$r=1,\dots,7$, and $k\le4$) the constants make the bounds vacuous, so Section~\ref{sec:hlwy} tests the published fit
directly. If the lateral couplings vanish, $\Gamma$ becomes a tree, on which $\delta$ is additive along
paths~\cite[Prop.~3]{ChoiTan2011}. The metric property is Chebotarev's theorem; the killed-random-walk proof of
Appendix~\ref{app:forest} gives the two-sided bounds as well, and answers, for this kernel, Qi's question of when
$-\xi\log I$ obeys the triangle inequality~\cite[\S IV\,C]{Qi2013}: it does for $\delta$, and for $d$ up to an explicit
additive defect.

\subsection{Exact Haar latents carry a dichotomy}\label{sec:haar}

A fitted kernel returns its graph; we now ask where the boundary theory enters the exact latent law of a linear
hierarchical map. Let $\phi$ be the centred Gaussian field on
$\R$ with covariance $C_\Delta(x)=(|x|^{-2\Delta}-1)/(2\Delta)$ ($-\ln|x|$ at $\Delta=0$), a power law of scaling dimension
$\Delta\in(-1,\frac12)$ up to an additive constant ($\Delta=0$ is log-correlated, $\Delta<0$ is fractional-Brownian with Hurst
index $-\Delta$, and for $\Delta\ge\frac12$ Haar coefficients have no finite variance). Let the latents be the Haar wavelet coefficients $w_{l,j}$, where level
$l$ has width $2^l$. A latent whose support lies inside that of a latent $k$ levels up is its \emph{child}, at a relative
position $\tau\in(0,1)$ inside the \emph{ancestor}. The precise setting is in Appendix~\ref{app:haarstatement}.

\begin{result}[Residual-correlation geometry of exact Haar latents]\label{res:haar}
Let $-1<\Delta<\frac12$, $\Delta\ne-\frac12$, and place $w_{l,j}$ at the point $(2^l(j+\frac12),2^l)$ of the hyperbolic
half-plane. Along same-level pairs and along radial chains whose child stays at a fixed interior position $\tau$ of its ancestor (away
from the zeros of the function $h'_\Delta$ of Appendix~\ref{app:haarstatement}), the residual
mutual information obeys $-\ln I=2(1+\Delta)\,d_{H^2}+O(1)$: the geometry is isotropically hyperbolic with a slope set by
$1+\Delta$. Along a radial chain of depth $k$, where $d_{H^2}=k\ln2+O(1)$, this reads: the correlation coefficient decays at
$(1+\Delta)\ln2$ per layer in $-\ln|\rho|$. Along radial chains whose child touches the ancestor's jump set (relative
positions $0,\frac12,1$), it decays at $(1-|\Delta|)\ln2$ per layer instead, a ratio $(1-|\Delta|)/(1+\Delta)$ that is
below $1$ exactly when $\Delta>0$. (Formal statement: Theorem~\ref{thm:haar} and Corollary~\ref{cor:H2}.)
\end{result}

\paragraph{Why it holds: homogeneity and the jump set.} Scale covariance makes the correlation coefficient of two Haar
latents depend only on their relative geometry (Lemma~\ref{lem:homog}). Same-level pairs are then a Taylor expansion of
$C_\Delta$ at large separation, in which the Haar moments kill every odd order and the second moment fixes the exponent
$2+2\Delta$. Radial pairs reduce to the behaviour of $h_\Delta=C_\Delta*\chi$, the field the ancestor wavelet produces, near
the child. Away from the jumps $h_\Delta$ is smooth, and the child's first moment picks out its derivative
$h'_\Delta(\tau)$; at a jump $h_\Delta$ has a $|t|^{1-2\Delta}$ singularity, which dominates the smooth part exactly when
$\Delta>0$. The interior--singular dichotomy is the competition between these two terms (Figure~\ref{fig:haarmech}); Figure~\ref{fig:haar}
shows the exact readout.

The natural ``same position'' radial chain, at the edge or centre of each ancestor, is singular. On same-level and interior
chains $\Delta$ enters only through the common slope $2(1+\Delta)$, which a free global $\xi$ in~\eqref{eq:readout} absorbs,
so proportionality laws such as~\cite[Eq.~(18)]{HLWY2020} do not identify $\Delta$. A joint fit with one $\xi$ across same-level and singular radial chains
does identify $\Delta$ when $\Delta>0$, through the slope ratio $(1-\Delta)/(1+\Delta)$ (Remark~\ref{rem:identify}); the
identification is asymptotic, and at depths of a few layers the fitted ratio is strongly biased. In two dimensions the
tensor-product Haar latents behave differently, and we have no two-dimensional theorem (Appendix~\ref{app:haarstatement}).

\begin{figure}[tp]
\centering
\begin{tikzpicture}[x=9.0cm,y=0.85cm,>={Stealth[length=1.6mm]},font=\small]
  \draw[->] (-0.05,0) -- (1.08,0) node[right] {$y$};
  \draw[line width=0.9pt] (0,0) -- (0,1) -- (0.5,1) -- (0.5,-1) -- (1,-1) -- (1,0);
  \node[anchor=east] at (0,1) {$+1$};
  \node[anchor=east] at (0,-1) {$-1$};
  \foreach \x/\l in {0/0,0.5/\tfrac12,1/1} {\draw[black!60] (\x,0.08) -- (\x,-0.08); \node[below] at (\x,-1.75) {$\l$};}
  \begin{scope}[shift={(0.302,2.0)}]
    \draw[line width=0.8pt,blue!60!black] (0,0) -- (0,0.6) -- (0.0313,0.6) -- (0.0313,-0.6) -- (0.0625,-0.6) -- (0.0625,0);
  \end{scope}
  \node[blue!60!black,anchor=south] at (0.333,2.65) {interior child, $\tau\approx\frac13$};
  \begin{scope}[shift={(0,2.0)}]
    \draw[line width=0.8pt,red!60!black] (0,0) -- (0,0.6) -- (0.0313,0.6) -- (0.0313,-0.6) -- (0.0625,-0.6) -- (0.0625,0);
  \end{scope}
  \begin{scope}[shift={(0.5,2.0)}]
    \draw[line width=0.8pt,red!60!black] (0,0) -- (0,0.6) -- (0.0313,0.6) -- (0.0313,-0.6) -- (0.0625,-0.6) -- (0.0625,0);
  \end{scope}
  \node[red!60!black,anchor=south] at (0.06,2.65) {edge child};
  \node[red!60!black,anchor=west] at (0.575,2.35) {centre child};
  \draw[black!40] (-0.03,2) -- (1.03,2);
  \draw[dashed,black!60] (0.1464,-1.25) -- (0.1464,1.5);
  \node[anchor=south,black!70] at (0.1464,1.5) {$\tau_*$};
  \draw[dashed,black!60] (0.8536,-1.25) -- (0.8536,1.5);
  \node[anchor=south,black!70] at (0.8536,1.5) {$1-\tau_*$};
  \begin{scope}
    \clip (0,-1.7) rectangle (1,1.6);
    \draw[line width=0.7pt,black!55,domain=0.006:0.494,samples=120,smooth] plot (\x,{0.25*(-ln(\x)+2*ln(0.5-\x)-ln(1-\x))});
    \draw[line width=0.7pt,black!55,domain=0.506:0.994,samples=120,smooth] plot (\x,{0.25*(-ln(\x)+2*ln(\x-0.5)-ln(1-\x))});
  \end{scope}
  \node[black!60,anchor=west] at (0.62,0.55) {$\tfrac14h'_0(\tau)$};
\end{tikzpicture}
\caption{The mechanism of Result~\ref{res:haar}. Black: the ancestor Haar wavelet, with jumps at $0,\frac12,1$. Grey:
$h'_0=\frac{d}{d\tau}(C_0*\chi)$ at $\Delta=0$ (scaled), which diverges at the jumps and vanishes at $\tau_*=(2-\sqrt2)/4$ and
$1-\tau_*$. Above: children of the ancestor, $2^k$ times narrower (drawn much wider than they are). An interior child
(blue) sees the smooth part of the ancestor's field through its first moment, $\propto h'_\Delta(\tau)$, and its correlation
with the ancestor decays at $(1+\Delta)\ln2$ per level. A child touching a jump (red) sees the singular part
$\propto\operatorname{sgn}(t)|t|^{1-2\Delta}$, which dominates for $\Delta>0$ and gives the slower rate $(1-\Delta)\ln2$.
Chains that keep a child at the edge or centre of every ancestor are singular.}
\label{fig:haarmech}
\end{figure}

\begin{figure}[tp]
\centering
\figpanel{fig5}{0.9\textwidth}
\caption{Residual geometry of exact Haar latents of the field with covariance $C_\Delta$. The readout is
$-\ln I$, with $I=-\frac12\ln(1-\rho^2)$, against the hyperbolic distance between the points
$(2^l(j+\frac12),2^l)$ assigned to the latents (Corollary~\ref{cor:H2}). Circles: same-level pairs at separation
$r=2,\dots,128$. Squares: interior radial chains, with the child centred nearest $\tau=\frac13$ of its ancestor.
Triangles and diamonds: singular radial chains, with the child at the left edge or at the centre of the ancestor.
Radial depths are $k=1,\dots,14$, and $k\ge3$ for the interior chain. Guide lines have slopes $2(1+\Delta)$ and
$2(1-|\Delta|)$.
(a) $\Delta=0.25$: same-level and interior chains share the slope $2(1+\Delta)=2.5$, and singular chains decay at
$2(1-\Delta)=1.5$.
(b) $\Delta=-0.25$: all four families decay at the same slope $1.5$, so the geometry is isotropic.
(c) Lee and Qi's exact holographic mapping of the massless lattice Dirac fermion (Haar wavelets, infinite chain):
the bulk propagator between a layer-1 wavelet and a layer-$n$ wavelet, against the layer difference. The interior
chain decays at $\frac32\ln2$ per layer, and the edge and centre chains decay at $\frac12\ln2$ per layer
(Numerical result~\ref{num:leeqi}). Guide lines have these slopes. The fermion kernel is odd and has the formal
value $\Delta=\frac12$, outside the range of Result~\ref{res:haar}, so panel (c) is a computation in one model.}
\label{fig:haar}
\end{figure}

\subsection{The anisotropy of the exact holographic mapping}\label{sec:leeqi}

Qi's exact holographic mapping of the massless Dirac fermion~\cite{Qi2013} gives a bulk with $d\propto\log|x-y|$ laterally and
$d\propto|n-m|$ radially, ``although the slope gives a different correlation length $\xi$''~\cite[p.~4]{Qi2013}: the slopes
$R/\xi$ of $-\log I$ against hyperbolic distance, in units of the AdS radius $R$, differ by a factor of about $3$ between the
angular and radial directions. Lee and Qi derived both laws analytically~\cite[Eqs.~(37), (42)]{LeeQi2016}, attributed the
difference to the mapping not preserving ``the entire conformal symmetry of AdS space''~\cite[\S IV\,B, p.~11]{LeeQi2016}, and
observed that ``the power-law decay rate is entirely determined by the analytic properties of the chosen EHM basis at that IR
point''~\cite[App.~C, p.~24]{LeeQi2016}. Result~\ref{res:haar} adds that the rate also depends on the chain. The two views are
compatible, since the jumps that make a chain singular are lattice-scale structure of the Haar basis. Lee and Qi's radial pairs
place the layer-1 site at the left edge of the layer-$n$ wavelet, a singular chain in the sense of Theorem~\ref{thm:haar}(c).

\begin{numres}[The Lee--Qi anisotropy is accounted for by singular chains]\label{num:leeqi}
In Lee and Qi's exact model (Haar wavelets, infinite chain, propagator $G_{12}(x)=-\frac{i}{2\pi}\,(x-\frac12)^{-1}$), interior radial
chains decay at $\frac32\ln2$ per layer, so that the slope $2(1+\Delta)=3$ of $-\log I$ against hyperbolic distance is the same
radially and angularly ($R/\xi_\rho=3=R/\xi_\theta$) and the geometry is isotropic, while edge and centre chains decay at
$\frac12\ln2$ per layer. Hence the radial--angular anisotropy of~\cite{LeeQi2016}, and the ratio of about $3$ between the
correlation lengths fitted in~\cite[Fig.~2]{Qi2013}, are accounted for by the choice of singular radial chains: along interior
chains the same mapping is isotropic.
\end{numres}

The fermion kernel is odd and has the formal value $\Delta=\frac12$, outside the range of Theorem~\ref{thm:haar}, so this is a
computation in one model, checked against Lee and Qi's exact results (Appendix~\ref{app:numerics}); the expansion behind the
theorem carries over formally.

\section{Case studies: three published pipelines}\label{sec:cases}

Each case study re-examines what a pipeline reports, rerunning the published test or objective where the published
information allows, and asks whether the objective or the readout fixes it. None concerns the trained networks themselves,
which we did not have.

\subsection{Neural-RG holography: the hyperbolicity test}\label{sec:hlwy}

The readout of~\cite{HLWY2020} is computed from the fitted kernel~\eqref{eq:E1}, so Result~\ref{res:forest} applies to the
object that is plotted. Asymptotically the two laws of Eq.~(18) are properties of the App.~E graph; at the published size the
bounds are vacuous, so we ask whether the published test separates the trained readout from kernels without boundary
information. We rebuilt the network and readout from the text and read the published Fig.~7 values from the PDF; the
trained kernel's couplings and $\xi,I_0$ are not reported. Hu et al.\
judge the scaling laws from their plots; we operationalize the test as the coefficient of determination $R^2$ of
least-squares fits of $\Dang$ against $\ln r$, $r=1,\dots,7$, averaged over the 256 decimators of the lowest layer, and of
$\Drad$ against the layer difference $k=1,\dots,4$, and we also compare the ratio of the angular to the radial slope. Neither
depends on $\xi$ or $I_0$.

\begin{numres}[The Eq.~(18) test does not discriminate]\label{num:eq18}
On the network of~\cite{HLWY2020} ($32\times32$ boundary, five layers), 576 kernels of the form~\eqref{eq:E1} built with no
boundary data were evaluated exactly, over two readings of ``nearest neighbors'' (the decimator graph, and the site lattice
of each layer) and periodic and open boundaries: $40$ with uniform couplings, $96$ at the corners of the box $[0.2,5]$, and
$440$ with random couplings in it (translation-invariant or independent; half of them trees, with every lateral coupling
removed). All of them give $R^2\ge0.95$ for both laws (range $0.950$--$0.9999$ over the $536$ non-uniform kernels;
$0.953$--$0.9999$ over the random ones alone). The published Fig.~7 has $R^2=0.9936$ (angular) and $0.9964$ (radial),
inside the range of the data-free kernels for every reading. The hyperbolic distance $H^3$ between the points the paper assigns
to decimators (centre projected to the boundary, $z=2^l$) gives angular $R^2=0.9894$, below most data-free kernels, and an
angular-to-radial slope ratio of $2.23$, against $0.830$ for Fig.~7.
\end{numres}

In a single further computation on the same network, data-free box-corner kernels with weak inter-scale coupling gave slope
ratios of $0.70$--$0.85$ with the decimator-graph reading of nearest neighbours and periodic boundaries (for example $0.849$,
with $R^2=0.9959$ and $0.9855$), and $0.81$--$0.97$ with open boundaries; both ranges bracket the published $0.830$. This was
computed for box-corner kernels only, not over the whole null ensemble.

\begin{figure}[tp]
\centering
\figpanel{fig4}{0.9\textwidth}
\caption{Kernel readouts and the design graph.
(a) The readout $\delta_{ij}=-\ln\rho_{ij}$ of the kernel $\KK=mI+\sum_e\lambda_e(e_i-e_j)(e_i-e_j)^{\mathsf T}$
on the decimator graph of the $32\times32$ boundary torus with five layers (341 vertices, 1020 edges counted with
multiplicity, maximal degree 9). The couplings $\lambda_e$ are drawn independently and uniformly from $[0.2,5]$, and
$m=25$. Grey: the range of $\delta_{ij}$ over all vertex pairs at each graph distance; line: the mean. Dashed and
dotted: the bounds of Result~\ref{res:forest}(ii), with $\alpha_1=0.442$, $\beta=2.06$ and $\alpha_2=6.89$.
(b) The statistic of the published hyperbolicity test, $R^2$ of the angular fit against $\ln r$ ($r=1,\dots,7$) and
of the radial fit against the layer difference ($1,\dots,4$). It is shown for 576 evaluations of kernels of the same form, built
with no boundary data, on the published five-layer network. There are 144 under each of four readings: two
readings of ``nearest neighbours'' (A and B), each with periodic and open boundaries. Over the four readings they
comprise 40 uniform kernels,
96 at the corners of the coupling box, and 440 random ones (translation-invariant or independent; half of them are
trees, with every lateral coupling removed). Star: the published Fig.~7, read from the vector graphics of the PDF. The data-free kernels have $R^2\ge0.950$ for both laws.}
\label{fig:forest}
\end{figure}

Two conclusions follow, both about what the test can establish. At this size the Eq.~(18) test does not discriminate the
boundary theory: the nearest-neighbour structure that App.~E imposes passes it with or without boundary data, and a tree
with no lateral couplings passes as well as the trained kernel. We did not measure the test's power against a null that
should not pass it. The slope ratio, which Hu et al.\ did not propose, is a sharper test; by it the published curves do not
match $H^3$ at the stated coordinates ($2.23$ against $0.830$), while some data-free kernels come close. The network
resembles MERA by design~\cite[p.~5]{HLWY2020}, and You, Yang and Qi note that fixing the architecture fixes the AdS
radius~\cite{YouYangQi2018}, so the graph is expected to shape the readout; Numerical result~\ref{num:eq18} adds that the
published test cannot separate the data's contribution from the graph's, in line with the authors' caution that a $c=1$
boundary theory should not have ``a classical dual description''~\cite[p.~8]{HLWY2020}. A discriminating test would
compare the fitted couplings $(\lambda_{ij},m)$ by layer with data-free nulls on the same graph, or would compare same-level
with singular radial chains of exact latents (Remark~\ref{rem:identify}).

\subsection{RGFlow: the coarse couplings and the exponent}\label{sec:rgflow}

\paragraph{The one-dimensional result.} \cite[App.~B]{ZFY2026} solves~\eqref{eq:symbol} within ``general size-3
convolution kernels'' and finds ``the unique solution reported in the main text'', the decimation coupling $r_\IR=r^2+4r$.
This is consistent with Result~\ref{res:1d}: size-3 kernels have finite range, hence entire symbols, so Result~\ref{res:1d}
applies with every $\delta$ and gives the same answer. It also gives the answer for every map that is local on a scale
shorter than the coarse correlation length, and shows that uniqueness stops exactly at that scale.

The uniqueness sentence of~\cite{ZFY2026} admits two readings. On the weaker one, suggested by ``after reaching a local
optimum'', the trained pipeline defines a function $K_\UV\mapsto K_\IR$, and the question is whether its value is
reproducible across starts, seeds and implementations. On the stronger one it concerns the minimizers of~\eqref{eq:loss},
and Result~\ref{res:zeros} then makes uniqueness, where it holds, a property of the class of maps. We address both. The authors note a related freedom themselves: ``It is evident that there is substantial freedom in the choice
of RG transformations as parameterized by some $\theta$, and most choices do not yield physically meaningful
predictions''~\cite[v1 p.~2]{ZFY2026}.

\paragraph{The two-dimensional runs, within general linear maps.} The published runs use coarse tori of $2\times2$ and
$3\times3$ sites, on which every map has finite range and the receptive field of three RGFlow layers covers the whole fine
torus. The strip conditions of Results~\ref{res:1d} and~\ref{res:2d} then have no content: identification by locality needs
a receptive field much shorter than the coarse correlation length, and that much shorter than the system. In the Gaussian
sector, Theorem~\ref{thm:zeros} already gives an exact zero at every $r_\IR>0$ among block-translation-invariant linear maps,
since the Gaussian Brenier map of Section~\ref{sec:objective} is linear and, by Theorem~\ref{thm:zeros}(b), commutes with cell
translations. The numerics ask whether a few layers of $3\times3$ kernels reach such zeros.

\begin{numres}[Numerical zeros at every tested mass with several convolution layers]\label{num:continuum}
For the Gaussian model ($u=0$, $r=0.5$) with general linear convolution layers, whose kernels are per-site-type $3\times3$
convolutions centred on each latent site, zero loss is reached at every tested $r_\IR\in\{0.2,0.6,1.2,2.25,3.5,6.0\}$: from
$4\times4$ to $2\times2$ with two layers, and from $6\times6$ to $3\times3$ with three layers, with residuals
$\max|T^{\mathsf T}\Omega_ZT-\Omega_\UV|\le3.6\times10^{-15}$. At $2\times2$, the single-layer searches return residuals
of $7\times10^{-3}$ to $2\times10^{-2}$.
\end{numres}

This shows non-selection within general linear convolutions at the published sizes, not that the published architecture
attains these zeros; the search, by a local optimizer from random starts, cannot show the absence of zeros elsewhere.

\paragraph{Within RGFlow's own architecture.} To see what selects the coupling inside the published class, we trained it on
the interacting theory (Appendix~\ref{app:numerics}).

\begin{numres}[In RGFlow's class, the loss at a fixed budget depends on the coupling, and the learned coupling on the start]\label{num:phi4}
Take $\phi^4$ on $4\times4\to2\times2$ at the fine coupling $K_\UV=(r,u)=(-2,2)$, close to the published fixed point
$(-1.97,2.13)$~\cite[\S IV\,B]{ZFY2026}, with RGFlow's architecture and its recipe of $40\,000$ iterations (hidden width
$16$ and $\tanh$ are our choices, since RGFlow does not state them).
\begin{enumerate}
\item[(i)] At five fixed coarse couplings no run reaches zero loss: the two-seed end-of-budget losses run from $0.237$ to
$0.704$, a factor of $3$, larger than the spread between the two seeds ($4$--$28\%$), and are $0.7$--$2.5\%$ of
$\E|\nabla S_\UV|^2$; their Monte Carlo standard errors are $120$ to $290$ times smaller.
\item[(ii)] With $K_\IR$ free and started at $K_\UV$, six runs end within $3\%$ of the line $r_\IR/u_\IR=-1$, on which $K_\UV$
lies and the classical minimum of the single-site potential stays at $\phi^2=-r/u=1$. They stay within $0.31$ of $K_\UV$ in
each coupling, over $u_\IR\in[1.69,2.05]$: four exact-gradient runs end at $r_\IR=-1.973\pm0.043$, and RGFlow's detached
gradient shifts $r_\IR$ by about $+0.25$. From shifted starts, in short runs of
$10\,000$ iterations that end at losses $2$ to $5$ times higher than the long runs, the learned $r_\IR$ ends anywhere from
$-2.47$ to $+1.27$.
\item[(iii)] In the Gaussian sector ($K_\UV=(0.5,0)$, $u_\IR=0$) the end-of-budget losses (one seed each) vary by a factor
of $82$ across $r_\IR\in\{0.6,1.2,2.125,3.5,6.0\}$, lowest at $r_\IR=(r^2+8r)/2=2.125$, where the determinant constraint of
a linear RealNVP map holds at the centre and the corner of the coarse Brillouin zone; the losses follow the constraint's
violation at all five couplings.
\end{enumerate}
Nothing converged by a tolerance: losses were still falling by about $10\%$ per $5000$ iterations at $40\,000$, so these are
losses at a fixed training budget, not floors of the class. One fine coupling, two seeds per fixed coupling, $2\times2$
only; $\nu$ was not computed.
\end{numres}

The constraint in (iii) comes from the class (Section~\ref{sec:setting}): a linear RealNVP map has the same symbol
determinant at every momentum, so an exact one would need $\det\Omega_\UV(q)/\omega_\IR(q)$ to be
constant over the coarse momenta; on the $2\times2$ coarse torus $q=(0,0)$ and $(\pi,\pi)$ give equal ratios exactly when
$r_\IR=(r^2+8r)/2$, and $(0,\pi)$ leaves a mismatch of $6\%$ there. RGFlow's scale networks depend on their input, so the
trained maps are not bound by this constraint; that the losses follow it is an observation at one budget. The coupling it
prefers is close to the physical one: $(r^2+8r)/2=4r+r^2/2$ has the same linear term as the decimation value $r^2+4r$, so
both give the eigenvalue $4=2^2$ at the Gaussian fixed point and $\nu=\frac12$ to leading order; at $r=0.5$, where we
trained, the values are $2.125$ and $2.25$. Near the published fixed point the runs also agree with RGFlow's picture, which
predicts $K_\IR\approx K_\UV$: the exact-gradient runs end within their seed spread of $K_\UV$, and the fixed-coupling loss
is lowest there.

\begin{figure}[tp]
\centering
\figpanel{fig2}{0.9\textwidth}
\caption{Exactness against the coarse mass $r_\IR$ in the Gaussian sector ($r=0.5$, $u=0$).
(a) General linear convolution maps, with per-site-type $3\times3$ kernels centred on each latent site: the smallest
residual $\max|T^{\mathsf T}\Omega_ZT-\Omega_\UV|$ found at each $r_\IR$. Two layers from $4\times4$ to $2\times2$
and three layers from $6\times6$ to $3\times3$ reach machine precision at every tested $r_\IR$
($\le8.9\times10^{-16}$ and $\le3.6\times10^{-15}$). One layer at $2\times2$ stays at
$7\times10^{-3}$--$2\times10^{-2}$. Crosses: an independent implementation in the Bloch basis, which minimizes the
norm $\|T^\dagger\Omega_ZT-\Omega_\UV\|$ ($\le4.3\times10^{-15}$ and $\le1.0\times10^{-14}$).
(b) RGFlow's RealNVP class on the same problem ($4\times4\to2\times2$, three RGFlow layers, published training
recipe, 40\,000 iterations, one seed per $r_\IR$). Diamonds: Fisher loss at the end of training relative to
$\E|\nabla_zS_\UV(T^{-1}z)|^2$, from $10^5$ fresh samples; the standard errors are smaller than the
markers. Grey curve (right axis): the determinant mismatch $\max R/\min R$ with
$R(q)=\det\Omega_\UV(q)/\omega_\IR(q)$ over $q\in\{0,\pi\}^2$. A linear RealNVP has a $q$-independent $\det\tilde T$
and can be exact only where this ratio is $1$. The losses follow the mismatch, with the lowest value at
$r_\IR=(r^2+8r)/2=2.125$ (dotted). The runs are not converged: at $r_\IR=2.125$ the loss was still falling at
40\,000 iterations. Hidden width 16 and $\tanh$ activations are our choices, since RGFlow does not state them.}
\label{fig:continuum}
\end{figure}

\begin{figure}[tp]
\centering
\figpanel{fig7}{0.8\textwidth}
\caption{Coarse couplings learned by RGFlow's RealNVP class in $\phi^4$, at $K_\UV=(r,u)=(-2,2)$ near the published fixed
point, from $4\times4$ to $2\times2$. The class has three RGFlow layers and 16\,620 parameters; hidden width 16 and
$\tanh$ are our choices. Training follows the published recipe (batch 100, Adam at $10^{-3}$, rate $\times0.85$
every 5000 iterations).
(a) Squares: fixed $K_\IR$ trained for 40\,000 iterations, labelled with the final Fisher loss averaged over two
seeds (standard errors 0.001--0.004 from $10^5$ samples). No $K_\IR$ reaches zero. The losses differ by a factor of
3, more than the spread between the two seeds. Circles: $K_\IR$ trained jointly with the map from $K_\UV$ (star) for 40\,000
iterations. Filled circles use the exact gradient, with four seeds. Open circles use the gradient that omits the
derivative of the sampling law, as in RGFlow's implementation, with two seeds. Arrows: $K_\IR$ trained from shifted
starts with the exact gradient, in short runs of 10\,000 iterations (rate $\times0.85$ every 1250); the triangles
are the end points.
(b) Enlargement of the region near $K_\UV$ (dashed box in (a)). All runs from $K_\UV$ end within 3\% of
$r_\IR/u_\IR=-1$ (dashed line). From shifted starts the end point depends on the start, with $r_\IR$ between
$-2.47$ and $1.27$. All runs are unconverged at a single $K_\UV$: losses were still falling at the end, and the
short runs end at losses of 0.64--1.07 against 0.21--0.30 for the 40\,000-iteration runs.}
\label{fig:phi4start}
\end{figure}

\paragraph{What this means for the reported couplings and exponent.} In the terms of Section~\ref{sec:profile}, the
objective does not select $K_\IR$ over all smooth bijections, nor within general linear maps at the published sizes
(Theorem~\ref{thm:zeros} and Numerical result~\ref{num:continuum}). In the RealNVP runs, the loss at a fixed budget depends
on $K_\IR$. The lowest tested Gaussian-sector loss occurs at the coupling for which the linear determinant constraint
holds at the centre and corner of the zone. The endpoints are also sensitive to the optimization: the gradient implementation moved $r_\IR$ by about $0.25$, against a spread of $0.04$ over four
exact-gradient seeds (two detached seeds, unconverged), where~\cite{ZFY2026} find that the two gradients
``share the same local minimum''; and in short runs the start moved it. Score-based divergences are also weakly sensitive to
the weights of well-separated modes~\cite{WenliangKanagawa2020}, and at $K_\UV$ the single-site potential is a double well,
which weakens small loss differences as a selection signal. We did not compute $\nu$, so we make no statement about which
exponent the class selects at the published sizes beyond the Gaussian-sector observation above. \cite{ZFY2026} report
$\nu=0.885\pm0.015$ at $2\times2$ (v1; $0.855\pm0.015$ in the published Table~1, and $0.958\pm0.015$ at $3\times3$, against
the exact $1$) and attribute the deviation to ``the extremely small sample size ($2\times2$)'' and to neglected higher-order
couplings~\cite[v1 p.~8]{ZFY2026}. By Result~\ref{res:2d}, larger lattices do not by themselves restore identification by
the objective; they move the question to approximate minimizers within a class, which Numerical result~\ref{num:phi4}
samples at $2\times2$.

\subsection{Inverse RG: inheritance and drift}\label{sec:irg}

\paragraph{The pipeline.} Inverse RG~\cite{Bachtis2024b} works on the overlap field $q_i=s_it_i$ of two replicas of the
three-dimensional $\pm J$ Edwards--Anderson model, with majority-rule blocking $B$ by a factor $2$~\cite{Bachtis2024a}. An
upscaler is trained so that upscaling blocked configurations of a training pair $L_t\to2L_t$ reproduces observables of the
original $2L_t$ configurations, such as the overlap and nearest-neighbour products~\cite[v2 p.~3]{Bachtis2024b}, and is then
iterated on Monte Carlo seeds of size $L$ to generate lattices of size $S=2^nL$. As we read the protocol, two-lattice
matching compares, at a common generated size $S$, the chain seeded at $L$ and inverse temperature $\beta'$ with the chain
seeded at $2L$ and $\beta$: $\beta'(\beta)$ solves $O_S^{(L)}(\beta')=O_S^{(2L)}(\beta)$ for an observable $O$, $\beta^*$ is its
fixed point, and $\nu$ follows from the slope there. Forward MCRG is the same matching with the $2L$ lattice blocked once
instead of the $L$ lattice upscaled. The author does not claim that the resulting $\nu$ ``is a conclusive result for the
exponent of the original spin glass Hamiltonian''~\cite[v2 p.~5]{Bachtis2024b}.

\paragraph{The question.} The upscaler is fitted at one pair of sizes. Does iterating it bring information about larger
sizes, or does it return the fixed point of the training pair? Write $\mu_\ell(\beta)$ for the law of the seeds of size
$\ell$, $\pi U$ and $\pi B$ for the laws of an upscaled and a blocked lattice, and $O$ for the matched observable. An
argument that we do not prove suggests the second answer under two assumptions: (A) the observable on an upscaled lattice is
a fixed monotone function of the observable one level down, $O(\pi U)=f(O(\pi))$ with the same strictly increasing $f$ for
the seeds and all their images under $U$; and (T) training succeeded at the seed pair, here also the training pair,
$f(O(\mu_{2L}(\beta)B))=O(\mu_{2L}(\beta))$. Matching at every generated size then reduces to forward MCRG of the pair, so
$\beta^*$ does not drift and equals the forward fixed point (Appendix~\ref{app:irg}). Closure enters through (A): if $U$
closes, $O(\pi UB)=O(\pi)$, so (A) says that on generated lattices the observable is a fixed monotone function of that of the
block image, the relation (T) asks of the $2L$ seeds. Neither closure nor (A) is enforced by the training loss. The closing branch has precedents: the inverse MCRG of Ron,
Swendsen and Brandt~\cite{RSB2002} constructs configurations that ``remain, under the application of a forward
renormalization group transformation, consistent with the original system''~\cite[p.~1]{Bachtis2026}, and in concurrent work
Bachtis shows analytically that such constrained inversion is exact at the fixed point of the forward transformation and
near-exact nearby~\cite{Bachtis2026}. We add the reading for learned upscalers, which need not close, and a small test.

\paragraph{Forward references.} We simulated the model at $L=4,8,16$ (Appendix~\ref{app:numerics}); $L=16$ did not pass
a pre-registered equilibration rule. On
the clean $4/8$ pair, forward MCRG ($8\to4$ against $4$) gives $\beta^*=0.754(21)$ and $\nu=1.60$ ($68\%$ range
$1.46$--$1.83$), against $\nu=1.32(15)$ for Bachtis's forward overlap MCRG on $16\to8\to4$~\cite[v2 \S4.3]{Bachtis2024a}; the
finite-size-scaling (FSS) crossings of $\xi/L$ and of the Binder ratio for $4/8$ sit at $\beta^*=0.841(45)$ and $0.927(55)$,
and the Janus value is $\beta_c=0.9075$, $\nu=2.562(42)$~\cite{BaityJesi2013}. At these sizes $\beta^*$, not $\nu$, separates
forward MCRG from FSS, so it is the primary reading below. The upscaler is a ten-parameter
stand-in for the published network: each fine overlap spin is $+1$ with probability $(1+\tanh h)/2$, where $h$ sums its
coarse neighbourhood with one translation-covariant weight per neighbour class. It is trained with the published observable
loss by Nelder--Mead, which reached its evaluation cap in every training.

\paragraph{Closure.} We measure closure on generated chains alone, as the agreement $\langle q^{(k)}\cdot B(q^{(k+1)})\rangle$
between a generated level $k$ and the blocked level above it. Of six non-degenerate upscalers (a seventh, with weights of
order $\pm800$, was excluded before generation), two close (agreement at least $0.98$) and four do not ($0.85$--$0.94$, or a
sign-inverting map, invisible to a loss whose observables are even in $q$). We chose closure as the stratifying variable
after seeing the runs, with the cut at the gap between the two groups, not at a preset threshold. Only one of the two
closing upscalers was trained on equilibrated data.

\begin{numres}[A closing upscaler inherits the forward fixed point of its training pair]\label{num:irgclose}
With the closing upscaler trained on the clean $4\to8$ pair, the inverse-RG fixed point equals forward MCRG of that pair at every
generated size, $\beta^*=0.745$--$0.761$ against $0.754(21)$ ($|z|\le1.4$), and it stays flat as the
generated size grows to $S=128$ ($\Delta\beta^*=+0.003(12)$ between $S=8$ and $S=128$). It sits about $3\sigma$ below the
finite-size-scaling crossings of $4/8$ and well below the Janus $\beta_c$. The exponent agrees with forward MCRG within error,
but at these sizes $\nu$ barely separates forward MCRG from finite-size scaling. An independent checker that reads only the stored
configurations finds zero mismatches in the summed overlap at every level and reproduces this upscaler's $\beta^*$
within $0.007$ (every checked $\beta^*$, closing or not, within $0.015$).
\end{numres}

\begin{numres}[Non-closing upscalers drifted, and the lower loss went to a non-closing upscaler]\label{num:irgdrift}
In the same setting the four non-closing upscalers match forward MCRG at the lowest generated level ($|\Delta\beta^*|\le0.027$),
and then their fixed point drifts with the generated size by $+0.08$ to $+0.20$ ($z$ from $5$ to $10$), toward or past the
finite-size-scaling crossings, with no common end point: one settles on the $\xi/L$ crossing of $4/8$ ($\beta^*=0.840$), another
reaches $0.959(29)$ at $S=128$, about $1.8\sigma$ above the Janus value, and two lose the fixed point inside the scanned window. In both training pairs, the
full-loss upscaler with the lower training loss is the one that does not close ($0.211$ against $0.341$ for $4\to8$; $0.214$
against $0.280$ for $8\to16$, on size-$16$ data that did not equilibrate).
\end{numres}

\begin{figure}[tp]
\centering
\figpanel{fig6}{0.9\textwidth}
\caption{Inverse RG for the three-dimensional $\pm J$ Edwards--Anderson model (periodic boundaries), from a small-lattice
computation (linear sizes $4$, $8$, $16$). The plot shows the
two-lattice matching fixed point $\beta^*$ of the observable $[\langle|q|\rangle]$ of the replica overlap, on chains generated up to
size $S$ by learned upscalers, each a 10-parameter local Bernoulli map that stands in for the published network. Error bars
and bands are bootstrap standard deviations (400 disorder resamples). Points are offset horizontally for
legibility.
(a) Seeds at $L=4,8$. (b) Seeds at $L=8,16$. Upscaler names give the training pair (U8: $4\to8$, U16: $8\to16$), the loss
and the training seed.
Solid black, filled markers: upscalers that close under majority blocking. Their minimum closure over temperature
is U8full0 0.991 and U16full1 0.981. Dashed grey, open markers: upscalers that do not close: U8full1 0.852,
U8ctrl0 0.892, U16full0 0.846, and U16ctrl0, which inverts sign. The dotted variants are the $K=8$ chains continued
to $S=128$. U8 upscalers were trained on the pair $4\rightarrow8$, U16 upscalers on $8\rightarrow16$, with the full
loss on $|q|$ and the overlap correlations at distances 1, 2 and 3 (`full`), or with $|q|$ and the distance-1
correlation only (`ctrl`). Grey band: forward MCRG of the seed
pair. Hatched band: FSS $\xi/L$ crossing of the seed sizes. Dash-dotted: the Janus estimate $\beta_c=1/1.1019$.
Crosses at the top edge: the matching has no fixed point in the window $\beta\in[0.667,1]$. The closing upscalers
stay at the forward-MCRG value as $S$ grows. The non-closing ones drift toward and past the FSS crossings, and they
end at different values. At $L=16$ the Monte Carlo data did not pass the pre-registered equilibration rule, so
panel (b) and every U16 upscaler carry that caveat. The trainings stopped at an evaluation cap and are not
converged, and each arm has one or two training seeds.}
\label{fig:irg}
\end{figure}

Three readings follow, at the strength of this evidence. The one clean closing upscaler returned the forward-MCRG fixed
point of its training pair, so iterating it added no information beyond that pair. The non-closing upscalers drifted by
upscaler-dependent amounts, and two ended near FSS or literature values, so such agreement is not by itself evidence for
the physics of larger sizes. In both training pairs the lower training loss went to the
non-closing upscaler; two comparisons cannot say whether the loss is blind to closure or works against it, but closure has
to be checked separately. The training-pair dependence of $\nu$ that the argument predicts is below our resolution
($\Delta(1/\nu)=-0.071(114)$ between the forward exponents of the $4/8$ and $8/16$ pairs). The limits are those of a
small-lattice test: a stand-in upscaler, one or two training seeds per loss, no training converged by tolerance, closure
chosen after the runs, one clean closing upscaler, and no lattice larger than $16$.

Two published results bear on this reading. Bachtis's inverse-RG exponent $\nu=1.35(5)$~\cite[v2 p.~5]{Bachtis2024b} agrees
with his forward overlap MCRG value $1.32(15)$~\cite[v2 \S4.3]{Bachtis2024a}, as inheritance predicts if his upscaler closes;
we did not test whether it does. Ran\c{c}on et al.\ use minimal upscalers for the two-dimensional Ising model that need not
undo blocking configuration by configuration, only approximately ``at the distribution level''~\cite[\S II]{Rancon2026},
and these reproduce critical scaling and nontrivial RG eigenvalues. So non-closure in our configuration-wise sense does not
by itself imply drift: our drift observation concerns only the three-dimensional $\pm J$ model at linear sizes up to $16$,
with our stand-in upscaler. Their distribution-level condition~\cite[Eq.~(8)]{Rancon2026} may play the role of closure; we
have not tested this.

\section{Diagnostics for practitioners}\label{sec:diagnostics}

The results suggest checks that a learned-RG or learned-geometry claim can be put to at modest cost, in the spirit of benchmark
tests for learned samplers~\cite{Ciarella2023}. Table~\ref{tab:diagnostics} gives a recipe for each, the pipelines it applies
to, and what a pass and a non-pass mean. The data-free null is the analogue of control tasks for probing
classifiers~\cite{HewittLiang2019}, and the closure check that of the cycle-consistency constraints of image
translation~\cite{Zhu2017}. Two cautions apply to all four. External agreement is not validation: agreement of an exponent
with finite-size scaling or literature values does not show that the method identified it, since non-closing upscalers and
non-local minimizers can produce such values (Numerical result~\ref{num:irgdrift}, Corollary~\ref{cor:nu}). And every
training should be run to a stated convergence tolerance; ours were not, which limits Numerical results~\ref{num:phi4}
to~\ref{num:irgdrift}.

\begin{table}[tp]
\centering
\small
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.14\textwidth}>{\raggedright\arraybackslash}p{0.32\textwidth}%
>{\raggedright\arraybackslash}p{0.13\textwidth}>{\raggedright\arraybackslash}p{0.33\textwidth}@{}}
\hline
Diagnostic & How to compute & Pipelines & What a pass and a non-pass mean \\
\hline
Data-free null &
Run the published readout or test on kernels, maps or upscalers built without the data: uniform and random couplings on the
same graph and coupling box, trees, untrained networks, with the same fitting procedure. Add a null that should not pass, to
measure power. &
Readouts; any learned map &
If the null passes, the statistic does not discriminate learned structure (Numerical result~\ref{num:eq18}); report a
statistic the null does not pass, such as a slope ratio or the comparison of same-level with singular chains
(Remark~\ref{rem:identify}). \\
Locality budget (linear maps) &
Fit the decay rate $\delta$ of the taps of the learned map and compare it with the inverse correlation length
$\kappa_\IR$ of the learned coarse coupling; check $\kappa_\IR=2\kappa_\UV$~\cite[Eq.~(21)]{ZFY2026}. For nonlinear
flows, the decay of the sample-averaged Jacobian $\E|\partial z_i/\partial\phi_j|$ with distance is a natural analogue,
which we have not tested. &
Bijective RG &
In the one-dimensional Gaussian chain, $\delta>\kappa_\IR$ forces the decimation coupling (Result~\ref{res:1d}); otherwise
every coarse mass with $\kappa_{r_\IR}\ge\delta$ is a zero. Needs receptive field $\ll$ coarse correlation length $\ll$ system
size, so it says nothing on $2\times2$ or $3\times3$ tori; in two dimensions no exact local map exists
(Result~\ref{res:2d}). \\
Spread and profile &
Train from several starts, seeds and gradient implementations to a stated tolerance; report the end points, and the loss
on a grid of fixed couplings (the profile loss of Section~\ref{sec:profile}). &
Bijective RG &
A common end point and a profile minimum sharper than the spread indicate selection by the class; a spread comparable to
$K_\IR-K_\UV$ means the reported flow, and $\nu$, are set by optimization (Numerical results~\ref{num:continuum}
and~\ref{num:phi4}). \\
Closure under blocking &
On generated data alone, measure the agreement $\langle q^{(k)}\cdot B(q^{(k+1)})\rangle$ between each generated level and
the blocked level above it, at every temperature, and stratify every exponent by it. &
Inverse RG; generative upscalers &
In our test the one clean closing upscaler inherited the forward fixed point of its training pair and non-closing
ones drifted
(Numerical results~\ref{num:irgclose} and~\ref{num:irgdrift}); select by closure, not by training loss. The threshold is
not preset: ours, $0.98$, was read off after the runs; a positive control trained with a closure penalty would calibrate
it. \\
\hline
\end{tabular}
\caption{Diagnostics for learned-RG and learned-geometry claims.}
\label{tab:diagnostics}
\end{table}

\section{Relation to earlier work}\label{sec:prior}

\paragraph{Non-identifiability.} Section~\ref{sec:objective} credits the ingredients of Result~\ref{res:zeros}; Locatello et
al.~\cite[Thm~1]{Locatello2019} make the corresponding point about disentangled representations, and Cotler and Rezchikov
observe that ``trivializing flows are not unique''~\cite[\S1.3]{CotlerRezchikov2023}. The target group has made related
remarks: Hu, Li, Wang and You call the trade-off between the map and the prior ``fundamentally required by the gauge
redundancy in the bulk gravity theory''~\cite[\S III, p.~4]{HLWY2020}, the RG-Flow paper notes that ``an arbitrary rotation of
the latent space leaves the likelihood unchanged''~\cite[\S2]{HuRGFlow2022}, and Hou and You write that ``the requirement for
bijectivity limits the possibilities for RG transformation''~\cite[\S IV]{HouYou2023}. Result~\ref{res:zeros} adds that the
freedom reaches the coarse couplings once the prior carries them.

\paragraph{Locality.} The forced value $r_0$ is the textbook decimation result, equivalent to $\kappa_\IR=2\kappa_\UV$,
which~\cite[Eq.~(21)]{ZFY2026} itself notes. Perfect actions of free fields can be made nearest-neighbour in $d=1$ but are only
exponentially local in $d>1$~\cite[\S2.5]{HasenfratzNiedermayer1994},~\cite{BietenholzWiese1996}; Lenggenhager et al.\ found
perfect RSMI coarse-graining converging to decimation for the Ising chain and contrasted two dimensions, where decimation
generates long-range interactions~\cite{Lenggenhager2020}; and quasi-locality quantizes RG eigenvalues~\cite[\S V\,A]{Rosten2012}.
Results~\ref{res:1d} and~\ref{res:2d} give a sharp, map-level form of these statements for exact Gaussian bijections, which
we are not aware of in the literature. They sharpen the uniqueness argument of~\cite[App.~B]{ZFY2026} from size-3 kernels to
every map that is local below the coarse correlation length, and show that this is where it stops.

\paragraph{Readouts.} Chebotarev introduced $-\ln$ of the normalized $(I+L)^{-1}$ as a graph-geodetic distance and proved the
metric property~\cite{Chebotarev2011,Chebotarev2011b}, the path-product property of inverse M-matrices
(cf.~\cite{JohnsonSmith1999}). Green-metric comparisons~\cite{BlachereHaissinskyMathieu2011} and decay bounds for inverses of
sparse matrices~\cite{BenziRazouk2007} are close relatives of Result~\ref{res:forest}; we add two-sided bounds with explicit
constants on finite inhomogeneous graphs with a mass term. Tree additivity~\cite[Prop.~3]{ChoiTan2011} explains why trees pass
the same tests. Evenbly and Vidal argued that
correlations in MPS and MERA are ``preconditioned by the geometry of the tensor network''~\cite{EvenblyVidal2011}, and You,
Yang and Qi that ``fixing the tensor network architecture and training the edge weights corresponds to fixing the AdS
radius''~\cite[\S IV]{YouYangQi2018}.

\paragraph{Wavelet latents.} Flandrin derived the within- and between-scale covariances of wavelet coefficients of
fractional Brownian motion~\cite{Flandrin1992}, and Dijkerman and Mazumdar showed that they decay ``exponentially fast
between scales and hyperbolically fast within scales''~\cite{DijkermanMazumdar1994}, in the words of~\cite{CraigmilePercival2005}.
In holography, Qi and Lee--Qi derived the free-fermion case~\cite{Qi2013,LeeQi2016}, Lee and Singh--Brennen related the AdS
radius to the wavelet~\cite{Lee2017,SinghBrennen2016}, and Vedl et al.\ found asymptotically AdS metrics with a
wavelet-dependent radius~\cite{Vedl2025}. Result~\ref{res:haar} adds the exact one-dimensional Haar statement for every
$\Delta\in(-1,\frac12)$ and the interior--singular dichotomy. Lee and Qi derived the free-fermion same-level and edge-chain
laws~\cite[Eqs.~(37), (42)]{LeeQi2016}; the isotropic interior-chain law is not in~\cite{Qi2013,LeeQi2016}.

\paragraph{Inverse RG.} Inverse MCRG goes back to Ron, Swendsen and Brandt~\cite{RSB2002}; Bachtis et al.\ formulated a learned
inverse in quantum field theory~\cite{Bachtis2022}, Bachtis introduced overlap RG transformations~\cite{Bachtis2024a} and their
learned inverse for the spin glass~\cite{Bachtis2024b}, and Ran\c{c}on et al.\ found that minimal upscalers reproduce critical
scaling in the two-dimensional Ising model~\cite{Rancon2026}. Bachtis's concurrent proof that constrained inversion is exact at
the fixed point~\cite{Bachtis2026} is the closing branch of Section~\ref{sec:irg} for constrained sampling rather than for a
learned upscaler. We do not replicate the published network, and assumption (A) of Section~\ref{sec:irg} may hold for some
upscaler classes and not others.

\paragraph{The pipelines.} We are not aware of a published comment on, or follow-up to, the identification claims
of~\cite{HLWY2020,ZFY2026,Bachtis2024b}.

\section{Discussion}\label{sec:disc}

\paragraph{Classical precedents.} The results place learned RG within the classical theory of RG non-uniqueness recalled in
the Introduction. Bell and Wilson's dependence of finite-lattice eigenvalues on a free rescaling parameter~\cite{BellWilson1975}
is the small-lattice phenomenon of Numerical result~\ref{num:continuum} with a hand-built parameter in place of a learned one,
and Corollary~\ref{cor:nu} and Result~\ref{res:1d} are bijective-map instances of Rosten's continuous spectrum without
quasi-locality and quantization with it~\cite{Rosten2012}. In the bijective setting the coarse-graining content lies in the
split of the latents into $\psi$ and $\eta$ and in the class of maps; lossy schemes are not exempt either, since the Gaussian
information bottleneck is invariant under invertible reparametrizations~\cite{KlinePalmer2021}. In inverse RG the
corresponding freedom is the upscaler's behaviour under blocking, which the observable loss does not fix.

\paragraph{What would make learned RG identifiable.} In one dimension, imposing uniform locality with a decay rate above the
coarse inverse correlation length identifies the coupling, and Result~\ref{res:1d} says this cannot be weakened. In two
dimensions exactness and locality are incompatible for a nearest-neighbour coarse family (Result~\ref{res:2d}), so one must
either enlarge the coarse family, as perfect actions do, or accept approximate minimizers, whose selected couplings are a
property of the class and the divergence; in the small Gaussian-sector runs of Numerical result~\ref{num:phi4}, the lowest tested RealNVP loss at the fixed
budget occurred near the decimation value. For inverse RG, closure separated inheritance from drift in our test, and
enforcing it, with a blocking-consistency term or by construction as in constrained Monte Carlo~\cite{RSB2002,Bachtis2026},
would make the inherited fixed point explicit. For readouts, the minimal requirement is a comparison with data-free kernels
on the same design graph.

\paragraph{Limits of the present results.} Results~\ref{res:1d} and~\ref{res:2d} are Gaussian and linear, and the sharpness of the
two-dimensional threshold is open. Result~\ref{res:haar} is one-dimensional; its two-dimensional analogue has additional zeros and
is only numerical. The $\phi^4$ computation reports unconverged losses at a fixed budget, at one fine coupling, with two seeds
per coupling, short runs from shifted starts, $2\times2$ only, our choice of width and activation, and no $\nu$. The
inverse-RG computation is statistical, on lattices up to linear size $16$, with a stand-in upscaler, one clean closing upscaler
and a stratifier chosen after the runs; resolving the training-pair dependence of $\nu$ needs equilibrated size-$16$ data and
a $16\to32$ pair. The power of the hyperbolicity test against a null that should not pass was not measured.

\backmatterbefore
\dataheading The code and data that support the findings of this article, with SHA-256 checksums, are openly
available~\cite{PeiCodeI}.

\backmatterafter

\appendix

\section{Formal statements and proofs: the objective and locality}\label{app:objective}

This appendix states Results~\ref{res:zeros}, \ref{res:1d} and~\ref{res:2d} formally and proves them, in the setting of
Section~\ref{sec:setting}.

\subsection{The zero-loss criterion and exact zeros}

\begin{lemma}[Zero-loss criterion]\label{lem:zero}
If $T$ and $T^{-1}$ are $C^2$, then $L(K,T)=D_F(Q_K\,\|\,T_\#P_\UV)$, where
$D_F(P\|Q)=\E_P|\nabla\log P-\nabla\log Q|^2$ is the Fisher divergence. Hence $L(K,T)=0$ if and only if
$T_\#P_\UV=Q_K$.
\end{lemma}

\begin{proof}[Proof of Lemma~\ref{lem:zero}]
Let $\ell(z)=\log Q_K(z)-\log(T_\#P_\UV)(z)$. Since the pushforward has density
$(T_\#P_\UV)(z)=P_\UV(T^{-1}z)\,|\det J_{T^{-1}}(z)|$,
\[
-\nabla\ell=\nabla\bigl(S_Z+\log\det J_{T^{-1}}\bigr)-\nabla\bigl(S_\UV\circ T^{-1}\bigr),
\]
so the integrand of~\eqref{eq:loss} is $|\nabla\ell|^2$ and $L=D_F(Q_K\|T_\#P_\UV)$. If $T_\#P_\UV=Q_K$ then $\ell\equiv0$. Conversely, if $L=0$ then $\nabla\ell=0$ almost everywhere, hence
everywhere since $\ell\in C^1$ ($T^{-1}\in C^2$), so $\ell$ is constant on the connected set $\R^n$, and normalization makes the
constant zero.
\end{proof}

\begin{theorem}[Exact, equivariant zeros; after~\cite{Papamakarios2021,HyvarinenPajunen1999,CorderoFigalli2019}]\label{thm:zeros}
Let $n\ge2$, let $S_\UV$ be a coercive polynomial on $\R^n$, and let $S_\IR(\cdot\,;K)$ be coercive polynomials on
$\R^{n_c}$, $n_c<n$. For every $K$:
\begin{enumerate}
\item[(a)] the Brenier map $T_K=\nabla u_K$ pushing $P_\UV$ forward to $Q_K$ is a $C^\infty$ diffeomorphism of $\R^n$, and
$L(K,T_K)=0$;
\item[(b)] if $g\in O(n)$ leaves both $P_\UV$ and $Q_K$ invariant, acting by the same matrix on $\phi$ and on the
zero-padded latent $z$, then $T_K\circ g=g\circ T_K$.
\end{enumerate}
Consequently the exact zeros of $L$, projected to the coarse couplings, form the whole family $\{K\}$, and this remains
true in any class of maps that contains the Brenier maps, including the subclass of maps equivariant under any group of
such $g$.
\end{theorem}

The proof below combines McCann's uniqueness of monotone maps~\cite{McCann1995} with the regularity theorem of
Cordero-Erausquin and Figalli~\cite[Thm~1\,(2-a)(ii)]{CorderoFigalli2019}, which applies to densities on all of $\R^n$ that
are locally bounded away from $0$ and $\infty$.

\begin{remark}[Scope]\label{rem:scope}
Theorem~\ref{thm:zeros} concerns the unconstrained class of diffeomorphisms. A triangular (Knothe--Rosenblatt) exact
zero also exists under the same coercive-polynomial hypothesis; for general strictly positive $C^1$ densities it need
not be $C^1$. For the RealNVP class of~\cite{ZFY2026} we do not know whether exact zeros exist. Distributional
universality of coupling flows~\cite[Thm~3]{Teshima2020} is proved for classes that interleave general affine layers
and use sup-universal coupling networks, which a fixed two-channel alternation with $3\times3$ convolutions is not shown
to satisfy; and convergence in distribution does not control the Fisher divergence~\eqref{eq:loss}.
\end{remark}

\begin{proof}[Proof of Theorem~\ref{thm:zeros}]
(a) $P_\UV$ is absolutely continuous, so by McCann's theorem~\cite{McCann1995} there is a convex $u_K$ with $(\nabla u_K)_\#P_\UV=Q_K$,
and $\nabla u_K$ is unique $P_\UV$-almost everywhere; no moment condition is needed (see also~\cite{Brenier1991}). The densities
$F=e^{-S_\UV}/Z$ and $G=e^{-S_\IR}\otimes\gamma/Z'$ are smooth and strictly positive on $\R^n$, so $F,1/F,G,1/G$ are bounded on
every ball, and $F,G\in C^{k,\beta}_{\mathrm{loc}}$ for every $k$. Cordero-Erausquin and Figalli~\cite[Thm~1]{CorderoFigalli2019}
then apply with $X=Y=\R^n$ (case (1) if $n=2$, case (2-a) if $n\ge3$): by part (i) $\nabla u_K$ is a homeomorphism of $\R^n$ onto
$\R^n$, and by part (ii) it is a $C^{k+1,\beta}_{\mathrm{loc}}$ diffeomorphism for every $k$, hence $C^\infty$. Lemma~\ref{lem:zero}
gives $L(K,T_K)=0$.

(b) Let $g\in O(n)$ preserve $P_\UV$ and $Q_K$. The map $x\mapsto g^{\mathsf T}\nabla u_K(gx)=\nabla(u_K\circ g)(x)$ is the gradient of
a convex function and pushes $P_\UV$ to $(g^{\mathsf T})_\#Q_K=Q_K$, because $gX\sim P_\UV$ when $X\sim P_\UV$. By uniqueness it equals
$\nabla u_K$ almost everywhere, and by continuity everywhere. For a lattice symmetry this requires the same permutation to preserve
the coarse sublattice: rotations and reflections must be about a $\psi$ site. For pairs $(g_\UV,g_Z)$ acting differently on the two
sides the argument does not apply, and an equivariant bijection need not exist.
\end{proof}

\subsection{One dimension}\label{app:1d}

In the setting of Section~\ref{sec:1d}:

\begin{theorem}[Locality identifies the one-dimensional flow, sharply]\label{thm:1d}
Let $r,r_\IR>0$.
\begin{enumerate}
\item[(a)] If $T$ is exact and $\tilde T$ extends holomorphically to the strip $\{|\mathrm{Im}\,q|<\delta\}$, then
$r_\IR=r_0$ or $\kappa_{r_\IR}\ge\delta$.
\item[(b)] For every $r_\IR>0$ there is an exact $T$ whose symbol is holomorphic on $\{|\mathrm{Im}\,q|<\kappa_{r_\IR}\}$.
Explicitly, with $T_\dec$ the decimation map~\eqref{eq:Tdec} and
\begin{equation}\label{eq:g}
g(z)=\frac{e^{\kappa_{r_0}/2}-e^{-\kappa_{r_0}/2}z}{e^{\kappa_{r_\IR}/2}-e^{-\kappa_{r_\IR}/2}z},
\end{equation}
the map $T_g$ with symbol $\operatorname{diag}(g(e^{iq}),1)\,\tilde T_\dec(q)$ is exact. When $r_\IR\neq r_0$, its
coarse row is one-sided with taps proportional to $e^{-\kappa_{r_\IR}j}$ for $j\ge1$, and $T_g^{-1}$ has taps
decaying like $e^{-2\kappa_rj}$.
\end{enumerate}
\end{theorem}

Write the decimation map of~\cite[Eqs.~(22)--(24)]{ZFY2026} (up to relabelling of the two sites of a cell) as
\begin{equation}\label{eq:Tdec}
\psi_k=\frac{\phi_{2k}}{\sqrt{r+2}},\qquad
\eta_k=\sqrt{r+2}\,\phi_{2k+1}-\frac{\phi_{2k}+\phi_{2k+2}}{\sqrt{r+2}} .
\end{equation}
Conditionally on the even sites, $\phi_{2k+1}$ is Gaussian with mean $(\phi_{2k}+\phi_{2k+2})/(r+2)$ and variance
$1/(r+2)$, so the $\eta_k$ are independent standard normals, independent of the even sites; integrating out the odd sites
leaves the coarse action $\frac12\sum_k[(\psi_{k+1}-\psi_k)^2+r_0\psi_k^2]$. So $T_\dec$ is exact with $r_\IR=r_0$, and
both $T_\dec$ and $T_\dec^{-1}$ have finite range.

\begin{proof}[Proof of Theorem~\ref{thm:1d}]
(a) The Fourier block of $S_\UV$ is $\Omega_\UV(q)=\begin{pmatrix}r+2&-(1+e^{-iq})\\-(1+e^{iq})&r+2\end{pmatrix}$, so
$\det\Omega_\UV(q)=(r+2)^2-2-2\cos q=\omega_{r_0}(q)$. Suppose $\tilde T$ is holomorphic on $\{|\mathrm{Im}\,q|<\delta\}$.
Then so is $\tilde T^*(q):=\tilde T(\bar q)^\dagger$, which equals $\tilde T(q)^\dagger$ for real $q$. The identity
$\tilde T^*\Omega_Z\tilde T=\Omega_\UV$ holds on $\R$, and both sides are holomorphic on the strip (the entries of
$\Omega_Z,\Omega_\UV$ are trigonometric polynomials), so it holds on the strip. Taking determinants,
\begin{equation}\label{eq:detid}
\det\tilde T^*(q)\;\omega_{r_\IR}(q)\;\det\tilde T(q)=\omega_{r_0}(q),\qquad|\mathrm{Im}\,q|<\delta .
\end{equation}
If $\kappa_{r_\IR}<\delta$, evaluate at $q_0=i\kappa_{r_\IR}$: $\omega_{r_\IR}(q_0)=r_\IR+2-2\cosh\kappa_{r_\IR}=0$, so
$\omega_{r_0}(q_0)=r_0+2-2\cosh\kappa_{r_\IR}=r_0-r_\IR=0$.

(b) Write $\kappa=\kappa_{r_\IR}$, $\kappa_0=\kappa_{r_0}$ and $\varepsilon_m(z)=e^{\kappa_m/2}-e^{-\kappa_m/2}z$, so that
$|\varepsilon_m(e^{iq})|^2=2\cosh\kappa_m-2\cos q=\omega_m(q)$ and $g=\varepsilon_{r_0}/\varepsilon_{r_\IR}$. Under
$T_\dec$, $\psi_\dec\sim P_\IR(r_0)$ and $\eta_\dec\sim\gamma$ are independent. The field $\psi'=g\,\psi_\dec$ (the filter
with symbol $g(e^{iq})$) has spectral density $|g|^2/\omega_{r_0}=1/\omega_{r_\IR}$, so $\psi'\sim P_\IR(r_\IR)$; it is a
function of $\psi_\dec$ alone, hence independent of $\eta'=\eta_\dec$. Since $g$ has no zero or pole on $|z|=1$, $T_g$ is
a bijection with inverse $T_\dec^{-1}\circ\operatorname{diag}(1/g,1)$. For $|z|<e^{\kappa}$,
\[
g(z)=e^{-\kappa/2}\bigl(e^{\kappa_0/2}-e^{-\kappa_0/2}z\bigr)\sum_{j\ge0}e^{-\kappa j}z^j,\qquad
[z^j]\,g=e^{-\kappa/2}\bigl(e^{\kappa_0/2}-e^{\kappa-\kappa_0/2}\bigr)e^{-\kappa j}\ (j\ge1),
\]
which is nonzero when $\kappa\ne\kappa_0$. With $z=e^{iq}$ the only singularity of the symbol is the pole at
$\mathrm{Im}\,q=-\kappa$, so it is holomorphic on $|\mathrm{Im}\,q|<\kappa$. Likewise $1/g=\varepsilon_{r_\IR}/\varepsilon_{r_0}$
has taps decaying like $e^{-\kappa_0j}=e^{-2\kappa_rj}$, and $T_\dec^{-1}$ has finite range.
\end{proof}

\begin{corollary}[The exponent of an unconstrained exact minimizer is arbitrary]\label{cor:nu}
For every $\lambda>1$ and $r>0$ the flow $r\mapsto\lambda r$ is realized by exact maps, namely $T_g$ with $r_\IR=\lambda r$. At the
Gaussian fixed point $r=0$ its linearized eigenvalue is $\lambda$, so the exponent read off it, $\nu=\ln2/\ln\lambda$, takes
every value in $(0,\infty)$. The localization length $1/\kappa_{\lambda r}$ of these maps diverges as $r\to0$; for
$\lambda=2$ it is $2.25$, $7.08$ and $22.4$ cells at $r=10^{-1},10^{-2},10^{-3}$. Conversely, a family of exact maps with
$r_\IR(r)\to0$ whose symbols are holomorphic on a fixed strip $|\mathrm{Im}\,q|<\delta$ has $r_\IR=r^2+4r$ once
$\kappa_{r_\IR}<\delta$, hence eigenvalue $4=2^2$ and the Gaussian value $\nu=\frac12$.
\end{corollary}

\subsection{Two dimensions}\label{app:2d}

In the setting of Section~\ref{sec:2d}:

\begin{theorem}[No exact local map in two dimensions]\label{thm:2d}
Let $r,r_\IR>0$ and $a(r_\IR):=\operatorname{arccosh}(1+r_\IR/4)$. The symbol of an exact block-translation-invariant
linear map is not holomorphic on any polystrip $\{|\mathrm{Im}\,q_1|,|\mathrm{Im}\,q_2|<\delta\}$ with $\delta>a(r_\IR)$.
In particular no finite-range linear map is exact, and the taps of an exact linear map cannot decay like
$e^{-\delta|x|}$ for any $\delta>a(r_\IR)$. Since $a(r_\IR)=\sqrt{r_\IR/2}\,(1+O(r_\IR))$, the forced localization length
is at least about $\sqrt{2/r_\IR}$, which diverges as the coarse theory approaches criticality.
\end{theorem}

\begin{lemma}[The fine determinant]\label{lem:det2d}
For the two-dimensional model of Theorem~\ref{thm:2d}, $\det\Omega_\UV(q)=P(\cos q_1,\cos q_2)$ with
\[
P(x,y)=R^4-2R^2(4+2x+2y)+4(x-y)^2,\qquad R=4+r .
\]
\end{lemma}

\begin{proof}[Proof of Theorem~\ref{thm:2d}]
Suppose $\tilde T$ is holomorphic on the polystrip $U_\delta=\{|\mathrm{Im}\,q_1|,|\mathrm{Im}\,q_2|<\delta\}$ with
$\delta>a:=a(r_\IR)$. As in one dimension, $\tilde T^*(q)=\tilde T(\bar q)^\dagger$ is holomorphic there and
\[
\det\tilde T^*(q)\;\omega_\IR(q)\;\det\tilde T(q)=P(\cos q_1,\cos q_2)\qquad(q\in U_\delta),
\]
since the three latent directions contribute a factor $1$. The point $(ia,ia)$ lies in $U_\delta$ and on the complex
curve $Z=\{\omega_\IR=0\}$, because $r_\IR+4-4\cosh a=0$. As $\partial_{q_2}\omega_\IR(ia,ia)=2\sin(ia)\ne0$, near $(ia,ia)$
the curve $Z$ is a holomorphic graph $q_2=\varphi(q_1)$ that stays inside $U_\delta$. On it the left side vanishes, so
$P(x,m-x)=0$ with $x=\cos q_1$ and $m=(r_\IR+4)/2$, because $\omega_\IR=0$ means $\cos q_1+\cos q_2=m$. As $q_1$ runs over a
neighbourhood of $ia$, $x=\cos q_1$ covers an open subset of $\C$, since $\cos$ is an open map. But
\[
P(x,m-x)=R^4-2R^2(4+2m)+4(2x-m)^2
\]
is a polynomial in $x$ with leading coefficient $16$, which cannot vanish on an open set. Hence no such $\tilde T$
exists. A finite-range map has an entire symbol, and taps decaying like $e^{-\delta|x|}$ give a symbol holomorphic on
$U_{\delta'}$ for every $\delta'<\delta$. Finally $\cosh a=1+r_\IR/4$ gives $a=\sqrt{r_\IR/2}\,(1+O(r_\IR))$.
\end{proof}

The point $(ia,ia)$ minimizes $\max_\mu|\mathrm{Im}\,q_\mu|$ over the zero set $Z$, so $a(r_\IR)$ is the best threshold this
argument gives; we do not know whether it is sharp.

\begin{proof}[Proof of Lemma~\ref{lem:det2d}]
The coarse momentum $q$ corresponds to the four fine momenta $k=(q+2\pi\nu)/2$, $\nu\in\{0,1\}^2$, and the $4\times4$ block
$\Omega_\UV(q)$ is unitarily equivalent to $\operatorname{diag}_\nu(4+r-2\cos k_1-2\cos k_2)$. Now $2\cos k_\mu=\pm2\cos(q_\mu/2)$ with
$a^2:=4\cos^2(q_1/2)=2+2\cos q_1$ and $b^2:=2+2\cos q_2$, so
\[
\det\Omega_\UV=\prod_{\pm,\pm}(R\mp a\mp b)=\bigl[R^2-(a+b)^2\bigr]\bigl[R^2-(a-b)^2\bigr]=R^4-2R^2(a^2+b^2)+(a^2-b^2)^2,
\]
which is $P(\cos q_1,\cos q_2)$.
\end{proof}

\section{Formal statements and proofs: kernel readouts}\label{app:forest}

Let $\Gamma=(V,E)$ be a finite connected multigraph (edges counted with multiplicity) with maximal degree $\degG$.
Let $\lambda\in[\Lambda_-,\Lambda_+]^E$ with $\Lambda_->0$, let $m>0$, and set
$\KK=mI+\sum_{e=\{i,j\}}\lambda_e(e_i-e_j)(e_i-e_j)^{\mathsf T}$, which is~\eqref{eq:E1}. Let $\GG=\KK^{-1}$,
$\rho_{ij}=\GG_{ij}/\sqrt{\GG_{ii}\GG_{jj}}$ and $\delta_{ij}=-\ln\rho_{ij}$, and write $d_\Gamma$ for the graph distance
and $\Lambda_\KK:=m+\degG\Lambda_+$ for the bound on the diagonal of $\KK$.

\begin{theorem}[The kernel readout is the forest distance of the design graph]\label{thm:forest}
In this setting the following hold.
\begin{enumerate}
\item[(i)] \cite{Chebotarev2011,Chebotarev2011b} For $i\ne j$, $0<\rho_{ij}<1$, and $\rho_{ik}\rho_{kj}\le\rho_{ij}$ for all
$i,j,k$. Hence $\delta$ is a metric on $V$.
\item[(ii)] For all $i\ne j$,
\[
\alpha_1\,d_\Gamma(i,j)-\beta\le\delta_{ij}\le\alpha_2\,d_\Gamma(i,j),\qquad
\alpha_1=\ln\frac{\Lambda_\KK}{\degG\Lambda_+},\quad\alpha_2=\ln\frac{\Lambda_\KK^2}{m\Lambda_-},\quad
\beta=2\ln\frac{\Lambda_\KK}{m}.
\]
\item[(iii)] Let $\xi,I_0>0$, $\rho_*=\degG\Lambda_+/\Lambda_\KK$ and $\epsilon=\xi\ln\bigl(1/(1-\rho_*^2)\bigr)$. Then for $i\ne j$
the readout~\eqref{eq:readout} satisfies $-\epsilon\le d_{ij}-\xi(2\delta_{ij}+\ln2I_0)\le0$.
\end{enumerate}
All constants depend only on $(m,\Lambda_\pm,\degG,\xi,I_0)$.
\end{theorem}

Since $\KK=m(I+L_{\lambda/m})$, with $L_{\lambda/m}$ the Laplacian of $\Gamma$ with edge weights $\lambda/m$, $\delta$ is exactly the
logarithmic forest distance of~\cite[Thm~1]{Chebotarev2011} at parameter value one; part (i) is Chebotarev's theorem, and we prove it below by a short killed-random-walk argument
because the same walk gives (ii). By (iii), $d$ obeys the triangle inequality up to the additive defect
$\max(0,2\epsilon-\xi\ln2I_0)$ (the question of Qi recalled in Section~\ref{sec:forest}).

\paragraph{The network of~\cite{HLWY2020}.} On a $2^L\times2^L$ boundary torus (periodicity is our reading; the paper
states no boundary condition), the decimators are $(l,p)$ with $l=1,\dots,L$ and $p\in(\Z/2^{L-l}\Z)^2$, levels ascending
from the ultraviolet. The \emph{decimator graph} $\Gamma_\dec$ has lateral edges $(l,p)\sim(l,p\pm e_\mu)$ and parent
edges $(l,p)\sim(l+1,\lfloor p/2\rfloor)$. We read App.~E's bulk graph $\Gamma$ as follows: each decimator carries three
bulk variables (the top one also carries the final renormalized variable), the variables of a decimator are mutual
neighbours, and lateral and parent edges are lifted between variables of the same type. Then for variables $i\in A$,
$j\in B$ of distinct decimators $d_\Gamma(i,j)\in\{d_\dec(A,B),d_\dec(A,B)+1\}$, and averaging Theorem~\ref{thm:forest}
over $A\times B$ gives
\begin{equation}\label{eq:Dbounds}
2\xi\alpha_1\,d_\dec(A,B)-b\le D(A:B)\le2\xi\alpha_2\bigl(d_\dec(A,B)+1\bigr)+b,\qquad b=2\xi\beta+\xi|\ln2I_0|+\epsilon .
\end{equation}
Other nearest-neighbour readings within bounded distance of $\Gamma_\dec$ change only the constants. The decimator graph is
a discrete analogue of the hyperbolic filling of the boundary lattice~\cite{BonkSaksman2018}, and its distances are as
follows.

\begin{lemma}[Decimator-graph distances]\label{lem:dec}
On $\Gamma_\dec$ for the $2^L\times2^L$ torus, the distance from $(l,p)$ to its ancestor at level $l+k$ is $k$, and for
$1\le r\le2^{L-l-1}$,
\[
2\log_2r-2.2\le d_\dec\bigl((l,p),(l,p+re_1)\bigr)\le2\lfloor\log_2r\rfloor+2 .
\]
\end{lemma}

\begin{corollary}[The two laws of Eq.~(18), for every boundary theory]\label{cor:eq18}
Let $\Dang(r)=D\bigl((l,p):(l,p+re_1)\bigr)$ and let $\Drad(k)$ be $D$ between $(l,p)$ and its ancestor at level $l+k$. With
couplings of~\eqref{eq:E1} in $[\Lambda_-,\Lambda_+]$ and $m$ fixed, for all $L$, $l$, $p$, $1\le r\le2^{L-l-1}$ and
$1\le k\le L-l$,
\begin{gather*}
2\xi\alpha_1(2\log_2r-2.2)-b\le\Dang(r)\le2\xi\alpha_2(2\log_2r+3)+b,\\
2\xi\alpha_1k-b\le\Drad(k)\le2\xi\alpha_2(k+1)+b .
\end{gather*}
\end{corollary}

The constants do not depend on the network size, the boundary action, the trained flow or the data. The corollary concerns the
asymptotic class: at the published size the bounds are vacuous (Section~\ref{sec:forest}).

\begin{proof}[Proof of Theorem~\ref{thm:forest}]
Write $\KK=D-A$ with $D=\operatorname{diag}(m+\sum_j\lambda_{ij})$ and $A\ge0$ supported on $E$. The matrix $P=D^{-1}A$ has row sums
$\sum_j\lambda_{ij}/(m+\sum_j\lambda_{ij})\le\theta:=\degG\Lambda_+/\Lambda_\KK<1$, since $x\mapsto x/(m+x)$ is increasing. Hence
$\GG=\sum_{n\ge0}P^nD^{-1}$ converges, and $\GG>0$ entrywise because $\Gamma$ is connected.

(i) $P$ is the transition matrix of a random walk killed at rate at least $1-\theta$. Let $N=(I-P)^{-1}$ and
$h_{ij}=\Pp_i(\text{the walk ever hits }j)$, with $h_{jj}=1$. The strong Markov property at the hitting time of $j$ gives
$N_{ij}=h_{ij}N_{jj}$, so $\GG_{ij}=N_{ij}/D_{jj}=h_{ij}\GG_{jj}$. Hitting $k$ and then $j$ is a sub-event of hitting $j$, so
$h_{ik}h_{kj}\le h_{ij}$, and therefore $\GG_{ik}\GG_{kj}=h_{ik}h_{kj}\GG_{kk}\GG_{jj}\le\GG_{ij}\GG_{kk}$. Dividing by
$\GG_{kk}\sqrt{\GG_{ii}\GG_{jj}}$ gives $\rho_{ik}\rho_{kj}\le\rho_{ij}$. Strict Cauchy--Schwarz for the positive definite $\GG$
gives $\rho_{ij}<1$.

(ii) If $d=d_\Gamma(i,j)$, then $(P^n)_{ij}=0$ for $n<d$, the row sums of $P^n$ are at most $\theta^n$, and $D^{-1}\le1/m$, so
$\GG_{ij}\le\sum_{n\ge d}\theta^n/m=\theta^d\Lambda_\KK/m^2$. Also $\GG_{ii}\ge(D^{-1})_{ii}\ge1/\Lambda_\KK$. Hence
$\rho_{ij}\le\Lambda_\KK\GG_{ij}\le\theta^d\Lambda_\KK^2/m^2$, which is the lower bound with $\alpha_1=\ln(1/\theta)$. For an edge
$\{a,b\}$, $h_{ab}\ge P_{ab}\ge\Lambda_-/\Lambda_\KK$, $\GG_{bb}\ge1/\Lambda_\KK$ and $\GG_{aa}\le\Lambda_\KK/m^2$, so
$\rho_{ab}=h_{ab}\sqrt{\GG_{bb}/\GG_{aa}}\ge m\Lambda_-/\Lambda_\KK^2$. Applying (i) along a geodesic gives
$\rho_{ij}\ge(m\Lambda_-/\Lambda_\KK^2)^d$, which is the upper bound.

(iii) By Gershgorin the spectrum of $\KK$ lies in $[m,m+2\degG\Lambda_+]$, so by interlacing every $2\times2$ principal block of
$\GG$ has condition number at most $c=(m+2\degG\Lambda_+)/m$, and $\rho_{ij}\le(c-1)/(c+1)=\rho_*$. For $0\le x\le\rho_*^2$,
$x\le-\ln(1-x)\le x/(1-\rho_*^2)$, so $\rho^2/2\le I\le\rho^2/(2(1-\rho_*^2))$, and $d=\xi(\ln I_0-\ln I)$ lies in
$[\xi(2\delta+\ln2I_0)-\epsilon,\ \xi(2\delta+\ln2I_0)]$.
\end{proof}

\begin{proof}[Proof of~\eqref{eq:Dbounds}]
Each edge of $\Gamma$ projects to an edge of $\Gamma_\dec$ or stays inside a decimator, so $d_\Gamma(i,j)\ge d_\dec(A,B)$. Conversely, a
path of same-type variables along a geodesic of $\Gamma_\dec$, followed by at most one intra-decimator step, joins $i$ to $j$. Average
(ii) and (iii) over $A\times B$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:dec}]
Every edge changes the level by at most one, and the parent chain attains $k$, so the vertical
distance is $k$. For the lateral upper bound, climb $k_0=\lfloor\log_2r\rfloor\le L-l-1$ levels from both endpoints; the two
ancestors are at lateral offset $1$ or $2$, which gives a path of length at most $2k_0+2$. For the lower bound, the projection
$(l,p)\mapsto(l,p\bmod2^{L-l})$ from the infinite tower to the torus is a covering of multigraphs, so a torus path lifts to a
path from $(l,p)$ to a lift of $(l,p+re_1)$, whose first coordinate differs by at least $\min(r,2^{L-l}-r)=r$; and the lateral
distance in two dimensions is at least that of the projection onto the first coordinate. Place the decimator $(l',p)$ at
$x_1=2^{l'}p_1$. A lateral step at level $l+j$ moves $x_1$ by $2^{l+j}$, and a vertical step whose upper endpoint is at level $l+j$
moves it by $0$ or $2^{l+j-1}$. Let the path have $T$ steps and highest level $l+K$. For each $1\le j\le K$ it contains an up-step
and a down-step between levels $l+j-1$ and $l+j$; these $2K$ steps move $x_1$ by at most $\sum_{j=1}^K2\cdot2^{l+j-1}=2^l(2^{K+1}-2)$,
and each of the other $T-2K$ steps by at most $2^{l+K}$. Hence $r2^l\le2^l(2^{K+1}-2)+(T-2K)2^{l+K}$, that is,
$T\ge2K+(r+2)2^{-K}-2\ge2K+r2^{-K}-2$. Minimizing over real $K$ gives $T\ge2\log_2r+2\log_2(\ln2/2)+2/\ln2-2>2\log_2r-2.2$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:eq18}]
Insert Lemma~\ref{lem:dec} into~\eqref{eq:Dbounds}, using $\lfloor\log_2r\rfloor\le\log_2r$.
\end{proof}

\section{Haar latents: statement and proofs}\label{app:haarstatement}

\paragraph{Residual geometry of exact Haar latents.} Let $-1<\Delta<\frac12$ with $\Delta\neq-\frac12$, and let $\phi$ be
the centred Gaussian generalized field on $\R$ with covariance kernel
\begin{equation}\label{eq:CDelta}
C_\Delta(x)=\frac{|x|^{-2\Delta}-1}{2\Delta}\quad(\Delta\neq0),\qquad C_0(x)=-\ln|x| .
\end{equation}
For $\Delta>0$ this is a power-law covariance up to an additive constant; for $\Delta\le0$ it is conditionally positive
definite of order one, which suffices because the test functions below have zero mean. Let
$\chi=\1_{[0,1/2)}-\1_{[1/2,1)}$ be the Haar wavelet, $\chi_{l,j}(y)=2^{-l/2}\chi(2^{-l}y-j)$ (level $l$ has width $2^l$),
$w_{l,j}=\langle\chi_{l,j},\phi\rangle$, and let $\rho$ denote the correlation coefficient of two latents. Put
\begin{equation}\label{eq:vh}
\begin{gathered}
v_\Delta:=\Var w_{0,0}=\frac{2^{2\Delta}-1}{\Delta(1-2\Delta)(2-2\Delta)}\quad(\Delta\ne0),\qquad v_0=\ln2,\\
h'_\Delta(\tau):=C_\Delta(\tau)-2C_\Delta(\tau-\tfrac12)+C_\Delta(\tau-1).
\end{gathered}
\end{equation}
A level-$l$ latent $w_{l,j'}$ whose support lies inside that of $w_{l+k,j}$ is a \emph{child} of that \emph{ancestor};
its \emph{relative position} $\tau\in(0,1)$ is the position of the child's centre in units of the ancestor's support.

\begin{theorem}[Residual-correlation geometry of exact Haar latents]\label{thm:haar}
Let $-1<\Delta<\frac12$, $\Delta\ne-\frac12$.
\begin{enumerate}
\item[(a)] \emph{Same level.} For every $l,j$ and $r\ge2$,
\[
-\ln|\rho(w_{l,j},w_{l,j+r})|=2(1+\Delta)\ln r+c_\Delta-\frac{(1+\Delta)(2\Delta+3)}{12\,r^2}+O(r^{-4}),\qquad
c_\Delta=\ln\frac{16\,v_\Delta}{|1+2\Delta|}.
\]
\item[(b)] \emph{Interior radial pairs.} For a child at relative position $\tau$ inside its ancestor $k$ levels up,
\[
-\ln|\rho|=(1+\Delta)\,k\ln2+\ln\frac{4\,v_\Delta}{|h'_\Delta(\tau)|}+O(4^{-k}),
\]
uniformly for $\tau$ in compact subsets of $(0,\frac12)\cup(\frac12,1)$ on which $h'_\Delta\ne0$ and for $k$ so large that
the child's support avoids $\{0,\frac12,1\}$.
\item[(c)] \emph{Singular radial pairs.} If the child's support has an endpoint in the ancestor's jump set (relative
positions $0,\frac12,1$), then as $k\to\infty$
\[
-\ln|\rho|=(1-|\Delta|)\,k\ln2+O(1)\quad(\Delta\ne0),\qquad -\ln|\rho|=k\ln2-\ln k+O(1)\quad(\Delta=0).
\]
\end{enumerate}
\end{theorem}

We prove parts (a) and (b) here and part (c) in Appendix~\ref{app:haar}. The starting point is exact homogeneity.

\begin{lemma}[Homogeneity]\label{lem:homog}
For test functions $f,f'$ with zero mean, $b\in\R$ and $s>0$, let $f_{s,b}(y)=s^{-1/2}f((y-b)/s)$. Then
$\Cov(\langle f_{s,b},\phi\rangle,\langle f'_{s,b},\phi\rangle)=s^{1-2\Delta}\Cov(\langle f,\phi\rangle,\langle f',\phi\rangle)$.
Hence the correlation coefficient of two Haar latents depends only on their relative geometry: for same-level pairs on the
separation $r$, and for child--ancestor pairs on the level difference $k$ and the relative position $\tau$.
\end{lemma}

\begin{proof}
$C_\Delta(sx)=s^{-2\Delta}C_\Delta(x)+\mathrm{const}$ ($-\ln s$ at $\Delta=0$), the constant drops out against zero-mean test
functions, and $C_\Delta$ depends only on differences.
\end{proof}

Let $M_n=\int_0^1y^n\chi(y)\,dy$, so $M_0=0$, $M_1=-\frac14$, $M_2=-\frac14$, $M_3=-\frac7{32}$, and let
$h_\Delta(y)=\int\chi(x)C_\Delta(y-x)\,dx$. Integrating by parts against the jumps of $\chi$ ($+1$ at $0$, $-2$ at $\frac12$,
$+1$ at $1$) gives $h_\Delta'(y)=C_\Delta(y)-2C_\Delta(y-\frac12)+C_\Delta(y-1)$, which is the function in~\eqref{eq:vh} and is
smooth away from $\{0,\frac12,1\}$.

\begin{proof}[Proof of Theorem~\ref{thm:haar}(a)]
By Lemma~\ref{lem:homog} take $l=j=0$. For $r\ge2$ the supports are disjoint and $C_\Delta$ is analytic on $[r-1,r+1]$, so
\[
\Cov(w_{0,0},w_{0,r})=\iint\chi(x)\chi(y)\,C_\Delta(r+y-x)\,dx\,dy=\sum_{n\ge0}\frac{C_\Delta^{(n)}(r)}{n!}\mu_n,
\]
where $\mu_n=\sum_{i=0}^n\binom ni(-1)^{n-i}M_iM_{n-i}$.
$\mu_0=\mu_1=0$ because $M_0=0$, every odd $\mu_n$ vanishes because the terms $i$ and $n-i$ cancel,
$\mu_2=-2M_1^2=-\frac18$ and $\mu_4=6M_2^2-8M_1M_3=-\frac1{16}$. With $C_\Delta''(r)=(1+2\Delta)r^{-2-2\Delta}$ and
$C_\Delta''''(r)=(1+2\Delta)(2+2\Delta)(3+2\Delta)r^{-4-2\Delta}$ (also at $\Delta=0$),
\[
\Cov(w_{0,0},w_{0,r})=-\frac{1+2\Delta}{16}\,r^{-2-2\Delta}\Bigl(1+\frac{(2+2\Delta)(3+2\Delta)}{24\,r^2}+O(r^{-4})\Bigr),
\]
the remainder being controlled by $\sup_{[r-1,r+1]}|C_\Delta^{(6)}|=O(r^{-6-2\Delta})$. Dividing by $v_\Delta$ and taking
logarithms gives (a), since $(2+2\Delta)(3+2\Delta)/24=(1+\Delta)(2\Delta+3)/12$. The value of $v_\Delta$ in~\eqref{eq:vh} is
the double integral of $\chi\otimes\chi$ against $C_\Delta$, computed from $F''=C_\Delta$ as $8F(\frac12)-2F(1)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:haar}(b)]
By Lemma~\ref{lem:homog} take the ancestor to be $w_{0,0}$ and the child $f(y)=s^{-1/2}\chi((y-\tau)/s+\frac12)$ with
$s=2^{-k}$. Then $\Cov=\int f\,h_\Delta=s^{1/2}\int_0^1\chi(t)\,h_\Delta(\tau+s(t-\frac12))\,dt$. Expanding $h_\Delta$ at $\tau$,
the constant term vanishes ($M_0=0$), the linear term gives $s\,h_\Delta'(\tau)\int\chi(t)(t-\frac12)\,dt=-\frac s4h_\Delta'(\tau)$,
and the quadratic term vanishes because $\chi(t)$ is odd about $t=\frac12$. So
$\Cov=-\frac14s^{3/2}h'_\Delta(\tau)\bigl(1+O(s^2)\bigr)$, with $O(s^2)$ uniform where $h'_\Delta\ne0$ and $h_\Delta$ is smooth.
Since $\Var(\text{child})=s^{1-2\Delta}v_\Delta$ and $\Var(\text{ancestor})=v_\Delta$,
$|\rho|=s^{1+\Delta}|h'_\Delta(\tau)|(1+O(s^2))/(4v_\Delta)$, which is (b).
\end{proof}

\begin{remark}[Zeros of $h'_\Delta$]\label{rem:zeros}
For $-\frac12<\Delta<\frac12$ the function $h'_\Delta$ has a zero $\tau_*\in(0,\frac12)$ and, by the symmetry
$h'_\Delta(1-\tau)=h'_\Delta(\tau)$, a zero at $1-\tau_*$: it is positive near $0$ (it tends to $+\infty$ for $\Delta\ge0$, and to
$(2^{1+2\Delta}-1)/(2|\Delta|)>0$ for $\Delta<0$) and negative near $\frac12$. At $\Delta=0$ they are exactly
$\tau_*=(2-\sqrt2)/4$ and $1-\tau_*=(2+\sqrt2)/4$. Near them the constant in (b) blows up and the estimate is not uniform; numerically, a chain kept at
$\tau_*$ for $\Delta=0$ has fitted slope $1.32$ per layer over $k=4,\dots,15$ instead of $\ln2$. For $-1<\Delta<-\frac12$,
$h'_\Delta$ is negative at both ends of $[0,\frac12]$; at $\Delta=-0.75$ a grid scan finds no zero, and then (b) holds
uniformly on $[0,1]$, singular positions included, in agreement with (c).
\end{remark}

\begin{corollary}[Hyperbolic reading]\label{cor:H2}
Assign to $w_{l,j}$ the point $p_{l,j}=(2^l(j+\frac12),2^l)$ of $H^2$ with metric $(dx^2+dz^2)/z^2$, and let
$I=-\frac12\ln(1-\rho^2)$. Then $-\ln I=2(1+\Delta)\,d_{H^2}+O(1)$ along same-level pairs and along radial pairs with $\tau$
as in Theorem~\ref{thm:haar}(b), while along singular radial pairs $-\ln I=2(1-|\Delta|)\,d_{H^2}+O(1)$ for $\Delta\ne0$ and
$-\ln I=2d_{H^2}-2\ln d_{H^2}+O(1)$ for $\Delta=0$. A different height scale $z=c\,2^l$ changes only the $O(1)$ terms.
\end{corollary}

\begin{proof}
$-\ln I=-2\ln|\rho|+\ln2+O(\rho^2)$. For same-level pairs $d_{H^2}=2\operatorname{arcsinh}(r/2)=2\ln r+O(1)$, and for a
child--ancestor pair $d_{H^2}=k\ln2+O(1)$, since the horizontal offset is at most the ancestor's width. Insert
Theorem~\ref{thm:haar}.
\end{proof}

\begin{remark}[What the exact latents identify]\label{rem:identify}
On same-level and interior chains the geometry is isotropic, and $\Delta$ enters the leading-order laws only through
the common slope $2(1+\Delta)$. A fit of the form~\eqref{eq:readout} with a free global $\xi$ absorbs that slope, so
separate proportionality laws such as~\cite[Eq.~(18)]{HLWY2020} do not identify $\Delta$. A joint fit with one $\xi$ across
same-level and singular radial chains does identify $\Delta$ when $\Delta>0$. Their slope ratio is
$(1-\Delta)/(1+\Delta)\in(\frac13,1)$, a strictly decreasing function of $\Delta\in(0,\frac12)$. For $-1<\Delta\le0$ the
ratio is $1$ (at $\Delta=0$ only up to a logarithmic correction), so $\Delta$ is again not identified. The identification is
asymptotic: at depths of a few layers the fitted ratio is strongly biased.
\end{remark}

In two dimensions the tensor-product Haar latents behave differently in ways that matter for readouts. Numerically, the
continuum exponents $2(n+\Delta)$ and $(n+\Delta)\ln2$ (with $n=1$ vanishing moment for horizontal and vertical wavelets and
$n=2$ for diagonal ones) hold along the axes, but there are angular zeros, same-level pairs of different types along an axis
are exactly uncorrelated by reflection symmetry, and singular chains have type-dependent exponents. We have no
two-dimensional theorem.

\section{Proof of Theorem~\ref{thm:haar}(c)}\label{app:haar}

Take the ancestor $w_{0,0}$. The reflection $y\mapsto1-y$ maps $\chi$ to $-\chi$, the child on $[1-s,1]$ to the child on
$[0,s]$, and the child on $[\frac12-s,\frac12]$ to the child on $[\frac12,\frac12+s]$, and leaves $|\rho|$ unchanged. So it
suffices to treat a jump $x_*\in\{0,\frac12\}$ of $\chi$, with jump $J\in\{1,-2\}$, and the child
$f(y)=s^{-1/2}\chi((y-x_*)/s)$ on $[x_*,x_*+s]$, $s=2^{-k}$. Near $x_*$,
$h'_\Delta(y)=J\,C_\Delta(y-x_*)+(\text{smooth})$, so with $t=y-x_*$,
\[
h_\Delta(y)=\frac{J}{2\Delta}\Bigl(\frac{\operatorname{sgn}(t)|t|^{1-2\Delta}}{1-2\Delta}-t\Bigr)+(\text{smooth})\quad(\Delta\ne0),\qquad
h_0(y)=-J\,(t\ln|t|-t)+(\text{smooth}).
\]
Then $\Cov=s^{1/2}\int_0^1\chi(t)\,h_\Delta(x_*+st)\,dt$, and $\Var(\text{child})=s^{1-2\Delta}v_\Delta$.

\emph{$0<\Delta<\frac12$.} With $a=1-2\Delta\in(0,1)$, $\int_0^1\chi(t)t^a\,dt=(2^{-a}-1)/(a+1)\ne0$, so the singular term contributes
$J s^{3/2-2\Delta}(2^{-a}-1)/(2\Delta(1-2\Delta)(2-2\Delta))$, while the smooth part contributes $O(s^{3/2})$. Hence
$|\rho|\asymp s^{3/2-2\Delta}/s^{(1-2\Delta)/2}=s^{1-\Delta}$, with relative error $O(s^{2\Delta})$.

\emph{$-1<\Delta<0$.} Now $C_\Delta$ is continuous, $h_\Delta\in C^1$, and the singular term is $O(s^{3/2+2|\Delta|})$. The linear term gives
$\Cov=M_1s^{3/2}h'_\Delta(x_*)+O(s^{3/2+\min(2|\Delta|,1)})$. In the normalization~\eqref{eq:CDelta}, $h'_\Delta(0)=(1-2^{1+2\Delta})/(2\Delta)$
and $h'_\Delta(\frac12)=2^{2\Delta}/\Delta$; both are nonzero for $\Delta\ne-\frac12$. So $|\rho|\asymp s^{1+\Delta}=s^{1-|\Delta|}$.

\emph{$\Delta=0$.} The singular term gives $-Js^{3/2}\bigl(M_1\ln s+\int_0^1\chi(t)\,t\ln t\,dt-M_1\bigr)$, whose leading part is
$-JM_1s^{3/2}\ln s$, of size $\frac{|J|}{4}s^{3/2}k\ln2$; the smooth part is $O(s^{3/2})$. With $v_0=\ln2$, $|\rho|=\frac{|J|}{4}ks(1+O(1/k))$,
so $-\ln|\rho|=k\ln2-\ln k+O(1)$.

The $O(1)$ terms are for fixed $\Delta$. They are not uniform in $k\ge1$: for instance $\rho=0$ for the edge child at
$k=2$ when $\Delta\approx-0.156$. Nor are they uniform in $\Delta$ near $-\frac12$. \qed

\section{Numerical methods}\label{app:numerics}

\paragraph{Numerical result~\ref{num:eq18}.} Kernels~\eqref{eq:E1} on the five-layer network of~\cite{HLWY2020} with 1024 bulk variables
(three per decimator; the final renormalized variable is attached to the top decimator) were factored with sparse LU, and the needed
entries of $\GG$ were obtained by solves against unit vectors; a dense inverse agrees to relative deviation $\le3.7\times10^{-15}$. Reading
A takes all variable pairs of laterally adjacent decimators and of parent--child decimators as neighbours; reading B places each variable on
its layer's lattice site and joins lattice nearest neighbours and nearest variables of the next layer. Uniform kernels used
$m/\lambda\in\{0.04,0.2,1,5,25\}$; random kernels drew $\lambda,m$ uniformly from $[0.2,5]$, either with one draw per
translation class or independently; trees set every lateral coupling to zero. Fits follow the configurations of Fig.~7: the angular
$D$ is averaged over all decimators of the lowest layer shifted along $x_1$ by $r=1,\dots,7$, and the radial $D$ over all of them and
their ancestors. Fig.~7 of~\cite{HLWY2020} is embedded as vector graphics; the plotted points were read from the PDF content stream, with
offset uncertainty $\pm0.003$ (angular) and $\pm0.008$ (radial) in units of $D$. The computation was implemented from the
paper's text alone.

\paragraph{Numerical result~\ref{num:continuum}.} The real-space residual $\max|T^{\mathsf T}\Omega_ZT-\Omega_\UV|$ was minimized over the kernel
entries with $r_\IR$ fixed, from random starts; the reported zeros were found by two independent implementations. The
second works in the Bloch basis and minimizes a matrix norm of the residual rather than its largest entry (crosses in
Figure~\ref{fig:continuum}(a)). The search shows that zeros
exist; it cannot show that they do not exist where none were found.

\paragraph{Remark~\ref{rem:zeros} and Numerical result~\ref{num:leeqi}.} One-dimensional Haar covariances were evaluated from exact closed forms in
60-digit arithmetic at $\Delta\in\{-0.75,-0.25,0,0.25,0.4\}$; the slopes in Theorem~\ref{thm:haar}(a) and~(c) and the constants $c_\Delta$ agree with the
theorem to four or five digits, and the remainder in (b) scales as $4^{-k}$. For the Lee--Qi model the Haar coefficients of the propagator $G_{12}(x)=-\frac{i}{2\pi}(x-\frac12)^{-1}$ on the infinite
chain were computed directly; the interior chain keeps the child near $\tau=\frac13$. The computation reproduces Lee and Qi's Eq.~(37)
($16\pi\,|u|\,\Delta x^3=0.9998$ at $\Delta x=256$) and their exact Eq.~(C9) ($0.112581$ against $10/(9\pi^2)=0.112579$)
before measuring the chains.

\paragraph{Numerical result~\ref{num:phi4}.} The loss is~\eqref{eq:loss}, Eq.~(10) of~\cite{ZFY2026}, with
$S_Z=S_\IR(\psi;K)+\frac12\eta\cdot\eta$, computed per sample by automatic differentiation in double precision. The model is
$S=\frac12\sum_{\langle ij\rangle}(\phi_i-\phi_j)^2+\sum_i(\frac r2\phi_i^2+\frac u4\phi_i^4)$ on periodic lattices~\cite[Eq.~(25)]{ZFY2026},
with the coarse family of the same form on $2\times2$; each bond of the $2\times2$ coarse torus is counted twice, as in the
Gaussian computation. The architecture follows~\cite[\S II and \S IV\,B, Fig.~2]{ZFY2026}: $\psi$ sits at one site per $2\times2$ cell
and the other three latents on the remaining sites; two channels alternate as conditioner and transformed channel in affine
couplings $x\leftarrow x\,e^{s(c)}+t(c)$, with $s,t$ from a $3\times3$ convolutional network ($1\to16\to16\to2$ channels, $\tanh$,
circular padding, last layer initialized at zero so that training starts at the identity map); two couplings form one RGFlow layer,
and three layers give $16\,620$ parameters. The recipe is that of~\cite[\S IV\,B]{ZFY2026}, reading ``reduced by 85\%'' as
multiplication of the learning rate by $0.85$ every $5000$ iterations (multiplication by $0.15$ would stop training after about
$15\,000$ iterations). Coarse samples $\psi\sim P_\IR(K)$ were drawn exactly by rejection from a Gaussian. With $K_\IR$ free,
$(r_\IR,u_\IR)$ were trained jointly with the map from $K_\UV$, with $u_\IR$ projected to $u_\IR\ge0.05$, using either the exact
gradient, which adds the derivative of the sampling law as the score-function term $-\Cov(\ell,\partial_KS_\IR)$, with $\ell$
the per-sample loss, or the detached gradient of RGFlow's implementation~\cite[v1 p.~10,
Note added]{ZFY2026}. Losses were evaluated on $10^5$ fresh samples ($5\times10^4$ for the shifted starts, which used $10\,000$
iterations with the learning rate reduced every $1250$). As a check, the computed loss of the identity map in the Gaussian case
agrees with its closed form $\operatorname{tr}(D\,\Omega_Z^{-1}D)$, $D=\Omega_Z-\Omega_\UV$, to $0.4\%$. The determinant mismatch in
Figure~\ref{fig:continuum}(b) is $\max_q R(q)/\min_q R(q)$ with $R=\det\Omega_\UV/\omega_\IR$ over the coarse momenta.

\paragraph{Numerical results~\ref{num:irgclose} and~\ref{num:irgdrift}.} Monte Carlo of the three-dimensional $\pm J$
Edwards--Anderson model used Metropolis sweeps with parallel tempering over $20$ temperatures in $[1.0,1.5]$ and Houdayer cluster
moves every sweep, with two replicas per disorder sample: $512$ samples with $2^{14}$ sweeps at $L=4$, $512$ with $2^{15}$ at $L=8$,
and $256$ at $L=16$ ($2^{16}$ sweeps, and a second run with $2^{15}$ sweeps on $34$ temperatures up to $T=2.02$). The equilibration
rule, fixed in advance, accepts a size if the last two logarithmic bins of $[q^2]$, the Binder ratio, the energy and the link
overlap agree within $2\sigma$ (paired); $L=4$ and $8$ pass, and $L=16$ did not in either run. The upscaler is a translation-covariant
local Bernoulli kernel from size $L$ to $2L$ with ten weights, trained by Nelder--Mead on the mean absolute error of the overlap
and of nearest-, next-nearest- and third-neighbour products (the full loss) or of the overlap and nearest-neighbour products (the control
loss), on even-indexed samples, with odd-indexed samples held out. Generated chains start from $32$ or $16$ (to $S=64$) or $8$ (to
$S=128$) evenly spaced Monte Carlo snapshots per sample at every temperature. Two-lattice matching uses $[\langle|q|\rangle]$
interpolated on the temperature grid; $1/\nu=\log_2$ of the matching slope at the fixed point. Error bars are standard deviations from a
joint disorder bootstrap ($400$ replicas, one resample per Monte Carlo size reused for every quantity), so differences are paired.
The independent checker reads only the stored packed configurations and the raw Monte Carlo data, recomputes the summed overlap,
applies its own majority rule and global polynomial matching, and runs its own bootstrap; it covers the chains of the
pre-registered upscalers, which stored configurations, and not the controls.

\section{The inheritance argument for inverse RG}\label{app:irg}

This appendix writes out the argument of Section~\ref{sec:irg}. It is not a theorem: assumption (A) is a hypothesis about a
trained upscaler, which we do not prove for any upscaler. Let the matching at generated size $S=2^nL$ compare the chain
seeded at $L$ and $\beta'$, with $n$ upscalings, against the chain seeded at $2L$ and $\beta$, with $n-1$. Under (A) the
observable on the first is $f^n(O(\mu_L(\beta')))$ and on the second $f^{n-1}(O(\mu_{2L}(\beta)))$, which by (T) equals
$f^n(O(\mu_{2L}(\beta)B))$. Since $f^n$ is injective, the matching condition at every $n$ is equivalent to
$O(\mu_L(\beta'))=O(\mu_{2L}(\beta)B)$, the forward two-lattice matching of the pair. So $\beta'(\beta)$, its fixed point
$\beta^*$ and the slope there do not depend on $S$, and they equal those of forward MCRG of the training pair. Two upscalers
trained on different pairs would then return different exponents, as different as the forward exponents of the two pairs.

Closure makes (A) a statement about blocking. If $B\circ U$ is the identity, every generated lattice blocks back to its
parent, $O(\pi UB)=O(\pi)$, and (A) becomes $O(\nu)=f(O(\nu B))$ for every generated law $\nu=\pi U$; (T) is the same
relation for the $2L$ seeds. Within one chain such an $f$ exists as soon as $O$ is strictly monotone in $\beta$ along it,
since each level is a one-parameter family in $\beta$; the content of (A) is that it is the same for both chains. An
approximate version, with closure and (A) holding up to small defects, would need control of the $\beta$-derivative of the
defects to bound the shift of $\nu$, and we have not attempted it.

{\small\raggedright

}

\end{document}